\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=27mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{booktabs,microtype,fancyhdr,xcolor}
\definecolor{linkblue}{RGB}{18,67,109}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
            bookmarksnumbered=true,unicode]{hyperref}
\hypersetup{
  pdftitle={Sum-of-squares barriers, coupled degree-six relaxations, and Clifford-hierarchy local symmetries for seven-qubit error detection},
  pdfauthor={Chucheng Xiang},
  pdfsubject={Quantum codes of distance two; exact certificates for scalar and coupled site-resolved moment problems and local symmetry classification},
  pdfkeywords={quantum error detection, sum of squares, moment matrices, semidefinite programming, Clifford hierarchy, local unitary symmetries}
}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\file}[1]{\texttt{\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}
\newtheorem{certificate}[lemma]{Certificate}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathcal C}

\newcommand{\EE}{\mathcal E}
\newcommand{\LL}{\mathcal L}
\newcommand{\LV}{\widehat{\mathcal L}}
\newcommand{\RR}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\id}{\mathrm{id}}
\newcommand{\T}{\mathsf T}
\newcommand{\eps}{\varepsilon}
\newcommand{\Xt}{\widetilde X}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\dyad}[1]{\ket{#1}\bra{#1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\vct}{vec}
\DeclareMathOperator{\PU}{PU}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\cyc}{cyc}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}

\title{\bfseries Sum-of-squares barriers, coupled degree-six relaxations,\\[2pt]
       and Clifford-hierarchy local symmetries for\\[2pt]
       seven-qubit error detection}
\author{Chucheng Xiang\\[3pt]
  \small\href{mailto:xcc2020@mail.ustc.edu.cn}{\texttt{xcc2020@mail.ustc.edu.cn}}\\[-1pt]
  \small\href{https://orcid.org/0009-0000-3310-5528}{ORCID: 0009-0000-3310-5528}}
\date{\small 27 December 2026 (Version 2.1.0)}

\begin{document}
\maketitle
\begin{abstract}
The largest dimension of a seven-qubit subspace detecting all single-qubit
errors (Open Quantum Problem A49) is known to be either 24 or 25. This
revised and expanded study consolidates and substantially sharpens our
earlier sum-of-squares (SOS) cutoff and symmetry results. First, we
establish the exact integer cutoff \(K=25\) for two scalar equality-ideal
relaxations---degree four in the projector and degree eight in the
encoding isometry, separately for pure and general codes---together with
a single unbinned integer dual excluding \(K=26\), and prove that every
four-copy positive operator inequality on \(P\) and its spin flip is
automatically closed under the degree-eight encoding lift. Second, for
any genuine \(((7,25,2))_2\) code we classify its projective group
\(G\le\PU(2)^7\) of local product symmetries: every two-site product
Pauli splits the code as \(13+12\), projective order six is excluded
(leaving orders in \(\{1,2,3,4,8\}\)), any element of order eight forces
the code to be pure and \(G\) to be a finite \(2\)-group with cyclic
order-eight diagonal subgroup, and in a single fixed product basis per
site all of \(G\) lies inside the third physical Clifford level
\(\CC_3^{(7)}\)---and inside the second level \(\CC_2^{(7)}\) whenever no
order-eight element occurs, in particular for every impure code. Third,
after refuting the version-one witness by the nonlinear single-orbit
weight-mass variance condition, we construct exact rational dimension-25
assignments for two coupled degree-six semidefinite relaxations (pure,
9,769 entries / 354 independent blocks; uniformly biased at
\(r_i=1/7000\), 20,178 entries / 208 independent blocks) linking the
72,407-row site-resolved multilinear Gram, full single-site repeated-axis
systems (including the 31-term \(S_4\) pure syzygy, continuous \(\SO(3)\)
rotation tensor identities, and exact universal impure erasure-complement
projections), and dynamic three-moment skew-spectrum forbidden-gap
localizers continuously across the entire physically admissible
third-moment interval. Finally, we exhibit an explicit active
three-coordinate degree-six inequality that passes on the Rains
dimension-24 control and on the pure dimension-25 witness, but fails
strictly along the entire displayed biased chord, proving that degree six
is not yet exhausted. Neither the symmetry restrictions nor the moment
barriers decide whether a dimension-25 code exists.
\end{abstract}

\paragraph{Revision note (v2.1.0).}
This version refines version~2.0.0 (which extended version~1.0.0,
\href{https://aixiv.online/abs/2612.07093}{\nolinkurl{aiXiv:2612.07093}},
\href{https://hexagonmath.org/2612.03946v1}{\nolinkurl{hexagon:2612.03946v1}}
\cite{XiangV1}, into a self-contained preprint and archive).
Sections~\ref{sec:normal}--\ref{sec:sieve} retain the complete version-one
proofs of the scalar SOS cutoffs (Theorem~\ref{th:cutoff}), the unbinned
dimension-26 dual, and the finite prime-power/order-12 symmetry sieve.
The version-two series adds: (i) the complete exclusion of projective
order six via the \(13+12\) two-site parity split
(Section~\ref{sec:order6}); (ii) order-eight purity forcing, diagonal
involution exclusion, and the unified-basis physical Clifford-hierarchy
dichotomy (Section~\ref{sec:order8}, completing
Theorem~\ref{th:symmetry}); (iii) the single-orbit weight-mass variance
cut, the four-copy positivity closure barrier, and exact rational
dimension-25 witnesses for coupled site-resolved, repeated-axis, impure
erasure-complement, and dynamic spectral-gap degree-six SDP relaxations
across the full admissible third-moment intervals
(Sections~\ref{sec:closure}--\ref{sec:coupled}, Theorem~\ref{th:coupled});
and (iv) an explicit active three-coordinate non-saturation witness on
the biased chord (Section~\ref{sec:nonsat}). Relative to version~2.0.0,
version~2.1.0 corrects the partial-trace prefactor and Cauchy--Schwarz
rank bound in the proof of Theorem~\ref{th:impure} (and states the
\(r_i\le5/59\) scope explicitly), sharpens the domain and open-interval
stationarity statement plus the repeated-spectrum description of \(W\) in
Proposition~\ref{prop:gaps}, and replaces all Python \texttt{assert}
checks in \file{standalone.py} with unconditional verifications so every
checker runs identically under \texttt{python3 -I} and
\texttt{python3 -O}; all certificate files are unchanged.

\section{Introduction}

Let \(\HH=(\C^2)^{\otimes 7}\), \(D=\dim\HH=128\), and let \(\EE\) be the
21 single-site nonidentity Pauli operators. A subspace \(\CC\subseteq\HH\)
of dimension \(K\), with orthogonal projector \(P\), detects every error
on one qubit if and only if
\begin{equation}\label{eq:detect}
 PEP=\frac{\Tr(PE)}{K}P\qquad(E\in\EE).
\end{equation}
Indeed the local Paulis and the identity span the one-site matrix algebra.
This is the detection form of the Knill--Laflamme condition \cite{KL}.
We write \(((7,K,2))_2\) for such a code, with distance \emph{at least}
two. Purity here means that all 21 scalars in \eqref{eq:detect} vanish.
Neither additivity nor any permutation symmetry is part of the definition.

The maximum possible \(K\) is Open Quantum Problem A49 \cite{A49}.
The five-qubit nonadditive code of Rains, Hardin, Shor and Sloane
\cite{RHSS} and the extension in Rains's 1997 preprint, published in
1999 \cite[Theorems 2 and 4]{Rains}, give a pure \(K=24\) code and the
upper bound \(K\le80/3\). The rational semidefinite programming (SDP)
table of Angl\`es Munn\'e and Huber \cite[Table 1]{AH} records \(24\)--\(26\).
The author's earlier work \cite{Xiang26} excludes general \(K=26\)
by coupling to one-qubit partial-trace complements and certifying a
cover of the remaining marginal parameters; see also \cite{XiangOdd}
for odd-length bounds and three-copy certificates. In particular,
\begin{equation}\label{eq:open}
 K_{\rm code}\in\{24,25\}.
\end{equation}
This paper addresses both halves of the remaining gap: how far polynomial
and operator-trace SDP relaxations can go before distinguishing 24 from
25, and how tightly local unitary symmetries constrain any hypothetical
dimension-25 code.

\subsection{Scalar cutoffs and four-copy closure}

For real polynomial equations \(h=0\) and even \(d\), a degree-\(d\)
\emph{pseudoexpectation} is a real linear functional on polynomials of total
degree at most \(d\) satisfying
\begin{equation}\label{eq:pseudo}
 \LL(1)=1,\qquad \LL(f^2)\ge0\quad(\deg f\le d/2),\qquad
 \LL(gh)=0\quad(\deg g+\deg h\le d).
\end{equation}
Complex equations mean their real and imaginary parts; extending \(\LL\)
complex linearly makes positivity equivalent to \(\LL(|f|^2)\ge0\) for
complex \(f\) of degree at most \(d/2\). A feasible \(\LL\) rules out a
degree-\(d\) refutation \(-1=\sum_i f_i^2+\sum_j g_jh_j\); see
\cite{Laurent} for the moment and SOS framework.

The \emph{projector system} consists of \(P=P^\dagger,\ P^2=P,\
\Tr P=K\) and \eqref{eq:detect} (adding \(\Tr(PE)=0\) in the pure case).
The \emph{encoding system}, on \(V\in\C^{D\times K}\), is
\begin{equation}\label{eq:encoding}
 V^\dagger V=I_K,\qquad
 V^\dagger EV=\frac{\Tr(V^\dagger EV)}{K}I_K\qquad(E\in\EE),
\end{equation}
with \(V^\dagger EV=0\) in the pure case. Throughout \(K\) is a positive
integer.

\begin{theorem}[Sharp scalar cutoffs]\label{th:cutoff}
The degree-four projector system is feasible exactly for
\(1\le K\le25\). The degree-eight encoding system is feasible for exactly
the same integers. Both statements hold separately for pure and general
codes. At \(K=25\) the functionals may be taken rational in real
coordinates. At \(K=26\) one degree-four certificate suffices for the
general projector system.
\end{theorem}

Substitution \(P=VV^\dagger\) transports a degree-four obstruction to
degree eight, whereas lifting a feasible degree-four moment tensor to
degree eight is genuinely stronger: our first rational projector witness
fails to lift, while our lifted witnesses pass all six logical
contraction families. Moreover, Proposition~\ref{prop:fourcopy} below
shows that \emph{every} four-copy positive operator inequality on \(P\)
and its spin flip \(Q=J\overline P J^\dagger\) is a degree-eight encoding
sum of squares, so no four-copy operator inequality on \((P,Q)\) alone
can break a degree-eight encoding witness.

\subsection{Local product symmetries and Clifford-hierarchy dichotomy}

For a genuine code let \(G\le\PU(2)^7\) consist of tuples of local
unitaries whose tensor product preserves \(\CC\), with each local phase
factored out. Site permutations and antiunitaries are excluded. The
\emph{support} of an element is the number of nonscalar factors. Let
\(\CC_2^{(1)}=\langle H,S\rangle\le U(2)\) be the single-qubit Clifford
group (projectively the octahedral group \(O\simeq S_4\le\SO(3)\)) and
\(\CC_3^{(1)}\) the third level of the single-qubit Clifford hierarchy
(containing \(\langle T,X\rangle\), whose projective image is the
dihedral group \(D_8\le\SO(3)\)).

\begin{theorem}[Local symmetries and physical Clifford-hierarchy dichotomy]\label{th:symmetry}
If a \(((7,25,2))_2\) code exists, then \(G\le\PU(2)^7\) is finite,
solvable, and acts projectively faithfully on \(\CC\), with the following
structure (no purity hypothesis is assumed in (a)--(c)):
\begin{enumerate}
\item[(a)] Every element of \(G\) has projective order in
\(\{1,2,3,4,8\}\); projective order six is impossible. Every two-site
product Pauli symmetry splits \(\CC\) into eigenspaces of dimensions
\(13\) and \(12\).
\item[(b)] Every element of order three has support at least six, and
every Sylow \(3\)-subgroup of \(G\) has order at most three.
\item[(c)] If \(G\) contains an element of order eight, then the code is
necessarily \emph{pure}, \(G\) is a finite \(2\)-group of exponent eight,
and the subgroup of \(G\) diagonal in an eigenbasis of that element is
cyclic of order eight.
\item[(d)] Up to a single fixed local change of basis per site
(independent of the group element), every element of \(G\) lifts to a
tensor product of single-qubit gates in the third physical Clifford level
\(\CC_3^{(7)}\); if \(G\) contains no element of order eight---in
particular, for every \emph{impure} \(((7,25,2))_2\) code---the entire
group \(G\) lifts into the second physical Clifford level \(\CC_2^{(7)}\).
\end{enumerate}
\end{theorem}

This is an exclusion theorem: it asserts neither that any nonidentity
symmetry exists nor that every listed order occurs, and it makes no
claim about Clifford operations on the 25-dimensional logical space.
The distinction between physical and projective logical actions is
central to transversal-gate restrictions \cite{EK}. Tiwari \cite{Tiwari}
proves finiteness in this range and gives erasure and fixed-Pauli-sector
obstructions without assuming uniform marginals; He, Zhang, Huang and
Zeng \cite[Section III]{He} derive finite representatives for diagonal
logical actions via common first moments and integer linear algebra.

\subsection{Coupled site-resolved, repeated-axis, and spectral-gap degree-six barriers}

On any single genuine code averaged over local rotations and site
permutations, the Pauli weight masses \(A_w\) are constant, forcing the
nonlinear single-orbit factorization \(\LL(A_iA_j)=\LL(A_i)\LL(A_j)\).
The version-one witness \file{logical-eight.json.gz} violates this
condition with exact positive \(A_2\)-variance
\(7991580783813565071/160000000000000000000000\). Replacing it by
exact rank-one-covariance four-copy tensors---pure
\file{factorized.json.gz} (\(A_1=0\)) and uniformly biased
\file{uniform.json.gz} (\(A_1=1/1000,\ r_i=\norm{\vec c_i}^2=1/7000\) at
each site)---and lifting to degree six in site-resolved, repeated-axis,
and spectral-gap operator traces yields our third main result.

\begin{theorem}[Coupled degree-six SDP barriers at \(K=25\)]\label{th:coupled}
Both \file{factorized.json.gz} (pure) and \file{uniform.json.gz}
(uniformly biased, \(r_i=1/7000\)) pass all 2,220 degree-four
Knill--Laflamme contractions and all 918 blocks of the degree-eight
encoding-coordinate lift, and admit exact rational degree-six extensions
coupled simultaneously to their full four-copy tensors:
\begin{enumerate}
\item[(a)] \emph{Pure coupled barrier.} A rational dictionary of 9,769
entries (\file{pure-central.json.gz}, together with endpoint dictionaries
\file{pure-lo.json.gz} and \file{pure-hi.json.gz}) simultaneously
satisfies the 72,505-row site-resolved multilinear and averaged-repeated
Gram, the full 311-row single-site \(S_4\) repeated-axis Gram and eight
two-sided localizer families (including the exact 31-term \(S_4\)
syzygy), 170 continuous \(\SO(3)\) rotation-tensor identities, six
foreign-site three-outcome partition stacks (orders 127--187), erasure
and rank-103 Cauchy borders, and dynamic three-moment skew-spectrum
forbidden-gap localizers continuously across the entire physically
admissible third-moment interval \(p_3\in[L_{\rm pure},U_{\rm pure}]\)
(354 independent blocks, 10,079 rows, rank 7,535; plus 106 continuation
PSD checks).
\item[(b)] \emph{Biased coupled barrier.} A rational dictionary of 20,178
entries (\file{biased-cuts.json.gz}, together with endpoints
\file{biased-lo.json.gz} and \file{biased-hi.json.gz}) simultaneously
satisfies the 72,407-row multilinear principal Gram, a 457-row
nonorthogonal repeated-frame system (365 orbits, 373 site links, 278
rotation-tensor checks), both sharp (\(1-r=6999/7000\)) and universal
non-uniform (\(54/59\)) two-sided degree-six localizers for the exact
impure erasure-complement projection \(D_i=(I-R_i^2-(1-r_i)P)/(1-r_i)\),
152 biased spectator-commutation identities, erasure and rank-103 borders,
and dynamic skew-spectrum localizers continuously across the entire
admissible interval \(p_3\in[L_{\rm bias},U_{\rm bias}]\) (208
independent blocks, 5,190 rows, rank 4,654; plus 82 continuation PSD
checks).
\end{enumerate}
All positivity claims are decided by exact integer or rational arithmetic
with strictly positive certified lower brackets on every nonzero
eigenvalue; Rains's genuine \(K=24\) code passes both independent
relaxations as an exact control.
\end{theorem}

Crucially, Theorem~\ref{th:coupled} does \emph{not} establish degree-six
saturation. In Section~\ref{sec:nonsat} we exhibit a concrete active
three-coordinate degree-six positivity condition
\(4m(\texttt{AAbPb})+4m(\texttt{AAbPab})+m(\texttt{AABaaB})\ge0\)
(associated with \(2R_bS_aQ+R_bS_aS_b\) for \(a\ne b\)) that holds on
Rains's code and on the pure witness, yet strictly refutes the entire
displayed biased chord. Concrete tightening therefore remains open inside
degree six itself, without yet requiring a higher-degree hierarchy
\cite{ANH}.

\section{Normalization and the easy ranks}\label{sec:normal}

Use the Pauli strings \(\sigma_a\) with \(a\in\{0,1,2,3\}^7\), in the order
\(I,\sigma_x,\sigma_y,\sigma_z\) at each site. Put
\[
 \tau=\Tr/D,\qquad C=D/K,\qquad X=CP=\sum_a x_a\sigma_a,\qquad
 x_a=\tau(X\sigma_a).
\]
Hermiticity makes the \(x_a\) real and the trace fixes \(x_0=1\), with
\(0\) also denoting the all-zero string. Eliminating these affine
relations preserves the degree budget. The remaining equations are
\begin{equation}\label{eq:pauli}
 X^2=CX,\qquad XEX=Cx_E X\quad(E\in\EE),
\end{equation}
with \(x_E=0\) added in the pure system.

\begin{lemma}\label{lem:transport}
An encoding pseudoexpectation of degree eight induces a projector
pseudoexpectation of degree four, with purity preserved.
\end{lemma}
\begin{proof}
Substitute \(P=VV^\dagger\). The two quadratic residuals become
\(V(V^\dagger V-I)V^\dagger\) and \(V\) times the second residual of
\eqref{eq:encoding} times \(V^\dagger\). The trace residual is a trace
of \(V^\dagger V-I\), and similarly for the pure trace equations. All
allowed multiples pull back with degree at most doubled, as do the
polynomials being squared.
\end{proof}

If purity is instead written only as \(PEP=0\), tracing and using
idempotence gives \(\Tr(PE)=0\) at cost two; since \(\LL(x_E^2)=0\) and
\(\sum_a\LL((x_E x_a)^2)=C\LL(x_E^2)=0\), each \(x_Ex_a\) is a null
vector of the positive moment form, recovering all degree-three
multipliers of \(x_E\).

\begin{lemma}[Shadow slack]\label{lem:shadow}
Write \(A_j=\sum_{\wt(a)=j}x_a^2\), where \(\wt\) counts nonidentity
sites. Let \(J=(i\sigma_y)^{\otimes7}\), \(\Xt=JX^\T J^\dagger\), and
\(S=\tau(X\Xt)\). Modulo the degree-four relations,
\begin{equation}\label{eq:slack}
 5C-24=(24-C)A_1+16(A_2+A_3)+8(A_4+A_5)+2S.
\end{equation}
Every degree-four projector pseudoexpectation has \(\LL(S)\ge0\).
\end{lemma}
\begin{proof}
This is the weight-zero shadow calculation underlying
\cite[Theorem 2]{Rains}; compare \cite{Tiwari}. Conjugating a Pauli
string by the 21 errors and summing gives the factor \(21-4\wt(a)\).
Taking \(\tau(X^2)\) and \(\sum_E\tau(XEXE)\) in \eqref{eq:pauli}
gives
\[
 \sum_j A_j=C,\qquad \sum_j(21-4j)A_j=CA_1.
\]
Spin flip multiplies \(\sigma_a\) by \((-1)^{\wt(a)}\). Inserting
\(S=\sum_j(-1)^j A_j\) and \(A_0=1\) yields \eqref{eq:slack}. Moreover,
\(C^2 S\equiv\tau(X^2\Xt^2)=\tau((X\Xt)^\dagger X\Xt)\) modulo degree-two
multiples of idempotence, a sum of squared moduli of quadratics divided
by \(D\).
\end{proof}

Consequently \(K\ge27\) is impossible, since \(5C-24<0\) while all right-hand
coefficients are positive. Every genuine code at \(K=25\) satisfies
\begin{equation}\label{eq:bloch}
 A_1\le\frac{5C-24}{24-C}=\frac5{59}.
\end{equation}
At the other end Rains's pure 24-dimensional code and its subspaces give
point evaluations for every \(K\le24\) (Appendix~\ref{app:replay}).

\section{Four-copy contraction coordinates}\label{sec:tensors}

\subsection{Specifying a functional}

At one site the real coefficient representation of local conjugation is
\(W=\mathbf1\oplus\RR^3\) under \(\SO(3)\). In spin notation,
\begin{equation}\label{eq:spins}
 W^{\otimes2}\simeq 2[0]\oplus3[1]\oplus[2],
\end{equation}
so the space of invariant four-tensors has dimension \(2^2+3^2+1^2=14\).
We use the basis \(B_0,\ldots,B_{13}\) on slots \(1,2,3,4\): an active
slot has Pauli label in \(\{1,2,3\}\), all other slots have label zero,
and the tensor vanishes outside the indicated support:
\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
\(j\) & Active slots & Tensor and ordering\\
\midrule
0 & none & value \(1\)\\
1--6 & two & Kronecker delta; pairs in lexicographic order\\
7--10 & three & \(\eps_{abc}\) in increasing slot order, by omitted slot\\
11--13 & four & products of deltas for \(12|34,13|24,14|23\)\\
\bottomrule
\end{tabular}
\end{center}
With \(\eps_{123}=1\), the ordinary Euclidean Gram is
\begin{equation}\label{eq:Bgram}
 \diag(1,3I_6,6I_4,6I_3+3\bm1\bm1^\T).
\end{equation}
For a seven-site word \(t=(t_1,\ldots,t_7)\) define
\(B_t=\bigotimes_{i=1}^7 B_{t_i}\) and \(T_t(x)=\ip{B_t}{x^{\otimes4}}\).
A certificate entry \(z_t\) specifies a \emph{contraction}
\(N\LL(T_t)=z_t\) with \(N=z_{(0,\ldots,0)}>0\), invariant under site
permutations and signed slot permutations (reordering alternating
tensors). Precomposing the linear map \(B_t\mapsto z_t/N\) with the
rational orthogonal projection \(\Pi\) onto local-rotation invariants
defines a genuine truncated functional on the commutative polynomial ring
with \(x_0=1\); lower-degree monomials are evaluated by padding with zero
strings. Site and rotation invariance are imposed on \(\LL\), not on a
putative code.

\subsection{Testing every equation}\label{sec:equations}

Allow the error label \(e\) to be the identity string as well, writing
idempotence as \(X\sigma_eX=Cx_eX\). Using external slots \((e,a,c,d)\)
for error, output Pauli coefficient, and multiplier \(x_cx_d\), define on
one site
\begin{equation}\label{eq:marked}
 (\mathcal K B_j)(p,q,c,d)=
 \sum_{e,a=0}^3 B_j(e,a,c,d)\frac{\Tr(\sigma_p\sigma_e\sigma_q\sigma_a)}{2}.
\end{equation}
The contracted equation polynomial for a word \(t\) is
\begin{equation}\label{eq:relation}
 R_t(x)=K\ip{\bigotimes_i\mathcal K B_{t_i}}{x^{\otimes4}}-D T_t(x),
\end{equation}
with zero or one active site in the error slot (5 choices at an unmarked
site, 9 at a marked site). Up to site permutations this yields
\(\binom{11}{4}+9\binom{10}{4}=2220\) tests.

\begin{lemma}\label{lem:allrelations}
For an invariant functional as above, vanishing of all 2,220 contractions
\(\LL(R_t)\) is equivalent to \eqref{eq:pauli} with all allowed
multipliers through degree four.
\end{lemma}
\begin{proof}
Before contraction, the evaluated residuals form an invariant tensor on
\((e,a,c,d)\). For each fixed error support the indicated products of
letters span the corresponding invariant space, so vanishing of every
pairing forces the tensor itself to vanish. Padding \(c\) or \(d\) covers
lower-degree multipliers, and conversely \eqref{eq:relation} is a linear
combination of allowed multiples.
\end{proof}

\section{Lifting the logical indices}\label{sec:lift}

Suppose \(K\ge4\) and \(\LL\) satisfies the projector equalities through
degree four. We construct the unique right-\(U(K)\)-invariant encoding
moment functional \(\LV\) inducing \(\LL\).

\subsection{The pairing prescription}

Write \(V_{r\alpha}\) and \(\overline V_{s\beta}\) for the formal complex
coordinates. Set unbalanced moments to zero. For \(0\le m\le4\) and
\(\pi\in S_m\), put \(\delta_\pi(\bm\alpha,\bm\beta)=\prod_{i=1}^m\delta_{\alpha_i,\beta_{\pi(i)}}\)
and \(T_\pi(\bm r,\bm s)=\LL(\prod_{i=1}^m P_{r_i,s_{\pi(i)}})\).
By Schur--Weyl duality \cite{FH}, the pairings \(\delta_\pi\) are
independent with Gram \(G_m(\pi,\rho)=K^{\cyc(\pi^{-1}\rho)}\), giving
the unitary Weingarten prescription \cite{CS}
\begin{equation}\label{eq:wg}
 \LV\!\left(\prod_{i=1}^m V_{r_i\alpha_i}\overline V_{s_i\beta_i}\right)
 =\sum_{\pi,\rho\in S_m}\delta_\pi(\bm\alpha,\bm\beta)
       (G_m^{-1})_{\pi,\rho}\,T_\rho(\bm r,\bm s),
\end{equation}
with \(\LV(1)=1\). This functional is real on real polynomials and
rational when \(\LL\) is rational.

\begin{lemma}\label{lem:encideal}
The functional \(\LV\) annihilates every product of an equation in
\eqref{eq:encoding} and a multiplier of degree at most six, preserving
purity.
\end{lemma}
\begin{proof}
Summing \(\sum_\alpha V_{r\alpha}\overline V_{s\alpha}\) inserts
\(P_{rs}\) by testing against all remaining pairings and invoking
uniqueness. For \(V^\dagger EV\) with free logical indices and a
balanced multiplier monomial, any pairing either closes the two inserted
indices into a loop (producing \(\Tr(PE)\) on the left and
\(K\cdot\Tr(PE)/K\) on the right) or attaches them to distinct pairs
(producing an entry of \(PEP\) on the left and \(\Tr(PE)P/K\) on the
right). At most two other \(P\)'s accompany a sandwich and at most three
accompany a trace, so the degree-four projector relations suffice
throughout. For \(E=I\) trace and idempotence apply; for pure data all
error factors vanish.
\end{proof}

\subsection{Positivity beyond invariant polynomials}

Charge (unbarred minus barred degree) decomposes \(\LV(f\bar g)\)
orthogonally. Within each charge, homogenize to degree four or three
using \(T=\Tr(V^\dagger V)/K\) via Lemma~\ref{lem:encideal}, and raise
degree three to four via \(\LV(|f|^2)=K^{-1}\sum_{r,\alpha}\LV(|V_{r\alpha}f|^2)\).
Thus bidegrees \((4,0),(3,1),(2,2)\) and their conjugates suffice without
averaging the test polynomial. Let \(\vct A=\sum_{ij}A_{ij}\ket i\otimes\ket j\),
\(W_P=\dyad{\vct P}\), \(U_\pi\) permute physical factors, \(\Gamma_q\)
be partial transpose on the last \(q\) factors, and
\(Z_m=\sum_{\pi\in S_m}(G_m^{-1})_{\pi,\id}\,U_\pi\) (\(Z_0=1\)).

\begin{proposition}[Logical sector test]\label{prop:sectors}
For each triple \((s,p,q)\) with \(2s+p+q=4,\ p\ge q\), define
\begin{equation}\label{eq:D}
 D_{s;p,q}=\LL\!\left[
 W_P^{\otimes s}\otimes\Gamma_q\big(P^{\otimes(p+q)}Z_{p+q}\big)\right].
\end{equation}
Then \(\LV\) is positive on all squared moduli through degree eight if
and only if these six matrices are positive semidefinite.
\end{proposition}
\begin{proof}
Consider the moment matrix \(Q\) of
\((\vct(VV^\dagger))^{\otimes s}\otimes V^{\otimes p}\otimes\overline V^{\otimes q}\)
against its conjugate transpose, starting at \(s=0\). On
\(E_0^{\otimes p}\otimes\overline E_0^{\otimes q}\) (\(E_0=\C^K\)), let
\(H\) be the joint kernel of all contractions \(C_{ij}\) between opposite
types. Because \(K\ge p+q\), logical \(U(K)\)-invariance expands \(Q\)
uniquely into pairings: horizontal pairings vanish on \(H\) and have
range in \(H^\perp\), while vertical permutations preserve \(H\), so \(H\)
and \(H^\perp\) decouple. Compressing to a logical basis tensor with
\(p+q\) distinct labels isolates the identity vertical coefficient
\(D_*=D_{s;p,q}\). Simultaneous permutation invariance on \(\Sigma=S_p\times S_q\)
forces \(D_\pi=R_\pi D_*=D_*R_\pi\), so on \(H\)
\begin{equation}\label{eq:vertical}
 \sum_{\pi\in\Sigma}(R_\pi D_*)\otimes L_\pi
 =|\Sigma|\left(\frac1{|\Sigma|}\sum_{\pi\in\Sigma}R_\pi\otimes L_\pi\right)(D_*\otimes I),
\end{equation}
where the orthogonal projection commutes with \(D_*\otimes I\). On
\(H^\perp=\sum_{ij}\im C_{ij}^\dagger\), moving the inserted contracted
pair in each summand to fixed positions by simultaneous physical and
logical permutations leaves the polynomial unchanged; adding the moved
coefficient tensors before squaring reduces the form to a restriction of
the next \(Q\) with indices \((s+1,p-1,q-1)\), retaining all cross terms.
Induction terminates when \(q=0\). Necessity is immediate since each
\(D_*\) is a compression of a degree-four polynomial array, and
conjugation exchanges \(p,q\).
\end{proof}

\subsection{One-pair terms and a failed lift}\label{sec:witness}

For two surviving factors, \(Z_2=(I-F/K)/(K^2-1)\) with swap \(F\). For
\((p,q)=(2,0)\) the commuting positive definite factor \(I-F/K\) may be
dropped; for \((1,1)\) it must be kept because \(((P\otimes P)F)^{\Gamma_1}=W_P\).
In the unitary basis \(\mathcal B\) with columns \(\vct(\sigma_a J)/\sqrt D\),
with \(M=\LL[(x\otimes x)(x\otimes x)^\T]\), the \(1+1\) test is
\begin{equation}\label{eq:variance}
 K\LL\!\left[xx^\T\otimes\mathcal B^\dagger(X\otimes\Xt)\mathcal B\right]-DM\succeq0,
\end{equation}
and the two-pair test is \(M\succeq0\). With \(X_2=\sum_{\wt(a)=2}x_a\sigma_a\)
and \(B=I+7X_2\),
\begin{equation}\label{eq:counter}
 \tau(XB\Xt B)=\frac{C^2}{D}\norm{V^\dagger BJ\overline V}_{\rm F}^2,
\end{equation}
a degree-eight encoding square. On the auxiliary projector-only witness
\file{quartic.json.gz}, \(\LL(\tau(XB\Xt B))=-131332233499/3750000000000<0\),
showing that an invariant degree-four projector solution need not lift.

\section{Physical positivity, rational witnesses, and the dimension-26 dual}\label{sec:physical}

\subsection{Local spin, site permutations, and coefficient Grams}

Identifying \(\overline{\C^2}\simeq\C^2\) via \(i\sigma_y\) makes the
four physical positions at each site four spin-\(1/2\) spaces; pairing in
twos via \(\vct(\sigma_a i\sigma_y)/\sqrt2\) identifies each pair with
\(W_\C\). Each matrix in \eqref{eq:D} commutes with \(\SU(2)^7\) and site
permutations. On \(W_\C^{\otimes2}\), use spin-zero embeddings
\(\ket{00},\sum_{a=1}^3\ket{aa}\), spin-one embeddings
\(\ket{0j},\ket{j0},\sum_{a,b}\eps_{jab}\ket{ab}\), and spin-two kernel
\(3\delta_{ac}\delta_{bd}+3\delta_{ad}\delta_{bc}-2\delta_{ab}\delta_{cd}\)
on active pairs. Fixing counts \((n_0,n_1,h)\) of spins \(0,1,2\), the
multiplicity form on \((\C^2)^{\otimes n_0}\otimes(\C^3)^{\otimes n_1}\)
commutes with \(S_{n_0}\times S_{n_1}\). By Schur--Weyl duality,
\((\C^r)^{\otimes n}=\bigoplus_{\lambda\vdash n,\ \ell(\lambda)\le r}U_\lambda^{(r)}\otimes F_\lambda\),
so testing one full copy of each \(U_\lambda^{(2)}\otimes U_\mu^{(3)}\)
is necessary and sufficient.

\begin{lemma}[Coefficient Gram test]\label{lem:chart}
Let \((a,b)\) count columns of lengths \(1,2\) of \(\lambda\) and
\((c,d,e)\) those of lengths \(1,2,3\) of \(\mu\). Full positivity is
equivalent to positivity of one coefficient Gram for each tuple
\begin{equation}\label{eq:shape}
 a+2b+c+2d+3e+h=7,\qquad a,b,c,d,e,h\ge0,
\end{equation}
obtained by taking the tensor product over columns of the first \(j\)
vectors of \((1,u),(0,1)\) and \((1,x,y),(0,1,z),(0,0,1)\), alternated on
each length-\(j\) column, with independent left and right parameters.
\end{lemma}
\begin{proof}
At zero parameters the tensor is a highest-weight vector of
\(U_\lambda^{(2)}\otimes U_\mu^{(3)}\) tensored with a single vector in
\(F_\lambda\otimes F_\mu\). Its lower unitriangular orbit spans the full
copy because lower unitriangular times upper triangular matrices form a
dense cell in \(\GL_r\) and upper triangular factors preserve the
highest-weight line. By polynomial interpolation the coefficient vectors
span the same space as the orbit.
\end{proof}

Applying local transforms site-by-site via
\(\sum_{j_1,\ldots,j_7}(\prod_\nu A_{t_\nu,j_\nu})z_{\operatorname{sort}(j_1,\ldots,j_7)}\)
and evaluating column wedges as minors \(\det(A_{I,J})\) converts
Lemma~\ref{lem:chart} into exact fraction-free integer elimination
(requiring every zero pivot to have a zero remaining row).

\begin{certificate}[Version-one dimension-25 witness]\label{cert:primal}
The file \file{logical-eight.json.gz} specifies 2,129 signed-orbit
representatives with \(N=831600000000000000000\). It passes all 2,220
equation tests and all six families in \eqref{eq:D} (918 blocks, 17,136
rows, 12,867 positive pivots; ranks \(1173,2326,2288,2480,2318,2282\);
and \eqref{eq:counter} equals \(6740233913813/37500000000000>0\)). Both
\file{check_lift.py} and the independent computational-basis verifier
\file{check_adversarial.py} (25,272 rows, same six ranks) confirm this in
exact integer arithmetic.
\end{certificate}

\subsection{A single general certificate at dimension 26}\label{sec:dual}

For the dimension-26 obstruction, no purity coordinate is set to zero.
Using the local quadratic-monomial spin kernels
\begin{equation}\label{eq:dualforms}
 \begin{pmatrix}b_0&b_6\\b_1&b_{11}\end{pmatrix},\quad
 \begin{pmatrix}
 b_5&b_4&b_7\\b_3&b_2&b_8\\b_9&b_{10}&b_{12}-b_{13}
 \end{pmatrix},\quad
 -2b_{11}+3b_{12}+3b_{13},
\end{equation}
taking sum and difference of the first two spin-one channels and phase
\(i\) on the third, and expanding column minors into site-averaged
compressions \(H_\nu(x)\) yields:

\begin{certificate}[Unbinned integer separator at \(K=26\)]\label{cert:dual}
With \(K=26\), \file{general-26.json.gz} gives 603 integer multipliers
\(u_t\) of \(\Re\overline{R_t}(x)\) and 236 positive definite integer
matrices \(Y_\nu\) (largest order 27; 1,390 strictly positive pivots)
such that, after signed copy reduction over all \(\binom{20}{7}=77520\)
sorted words,
\begin{align}
 \sum_t u_t\Re\overline{R_t}(x)+\sum_\nu\Tr(Y_\nu H_\nu(x))
  &=-N_*+\sum_{t\ne0} r_t\overline T_t(x),\label{eq:dual}\\
 N_*&=2010691608708247,\qquad \sum_{t\ne0}|r_t|=26230725.\notag
\end{align}
\end{certificate}

By \eqref{eq:Bgram}, every flattened local tensor has operator norm at
most \(3\), so \(|\LL(\overline T_t)|\le 3^7\Tr M=3^7C^2\) by trace
duality for \(M\succeq0\). At \(K=26\),
\begin{equation}\label{eq:ratio}
 \frac{26230725\cdot 3^7(128/26)^2}{2010691608708247}
 =\frac{234973575475200}{339806881871693743}<\frac1{1400}.
\end{equation}
Adding the nonnegative quadratic form \(z^\T(3^7rI-A)z\) absorbs the
residual into a literal degree-four SOS refutation.

\begin{proof}[Proof of Theorem~\ref{th:cutoff}]
Point evaluations handle \(K\le24\); Certificate~\ref{cert:primal} and
Proposition~\ref{prop:sectors} give pure (hence general) feasibility at
\(K=25\); Certificate~\ref{cert:dual} with \eqref{eq:ratio} excludes
general projector feasibility at \(K=26\); Lemma~\ref{lem:shadow} excludes
\(K\ge27\); and Lemma~\ref{lem:transport} transports upper bounds to
degree-eight encoding coordinates.
\end{proof}

\section{Finite local symmetries and the prime-power sieve}\label{sec:sieve}

In Sections~\ref{sec:sieve}--\ref{sec:order8}, assume \(P\) is a
\emph{genuine} rank-25 code projector, without assuming purity. Write
\(x\in\{0,1\}^7\) for a computational basis string.

\subsection{Common marginals, erasure, finiteness, and faithfulness}

Detection of all one-site matrix units makes every reduced density
\(\rho_i\) identical across all unit code vectors, with squared Bloch
lengths summing to \(A_1\le5/59\) by \eqref{eq:bloch}. In any product
basis the signed bits \(2x_i-1\) have common means \(c_i\) with
\begin{equation}\label{eq:means}
 \sum_{i=1}^7 c_i^2\le\frac5{59}.
\end{equation}
Every symmetry \(U=\bigotimes_i U_i\) satisfies \(U_i\rho_i U_i^\dagger=\rho_i\),
so a local eigenbasis diagonalizes both \(U_i\) and \(\rho_i\). Across
site \(i\), writing \(V=\ket0\otimes V_0+\ket1\otimes V_1\) gives
\begin{equation}\label{eq:erase}
 V_b^\dagger V_{b'}=\delta_{bb'}p_b I,\qquad p_0,p_1>0,\quad p_0+p_1=1.
\end{equation}
For an element of projective order \(q\) with local factors
\(\diag(1,\omega^{a_i})\), where \(\omega=e^{2\pi i/q}\) and
\(\gcd(q,a_1,\ldots,a_7)=1\), put \(F_t=\{x:a\cdot x\equiv t\bmod q\}\),
\(\CC_t=\CC\cap\operatorname{span}\{\ket x:x\in F_t\}\), and
\(d_t=\dim\CC_t\) (\(\sum_t d_t=25\)).

\begin{lemma}[Layer capacities]\label{lem:capacity}
For every \(t\), \(2d_t\le|F_t|\), and \(4d_t\le|F_t|\) if any site is
inactive. For each active site \(i\),
\begin{equation}\label{eq:edges}
 d_t+d_{t+a_i}\le \#\{x\in F_t:x_i=0\}.
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:erase}, erasing an inactive site places both orthogonal
rank-\(d_t\) images inside one six-bit fiber of size \(|F_t|/2\). Erasing
an active site \(i\) places the \(x_i=0\) image of \(\CC_t\) and the
\(x_i=1\) image of \(\CC_{t+a_i}\) orthogonally inside the same six-bit
charge-\(t\) fiber.
\end{proof}

\begin{lemma}[Finiteness and faithfulness]\label{lem:finitefaith}
The physical group \(G\le\PU(2)^7\) is finite, restriction \(G\to\PU(\CC)\)
is injective, and no nonidentity symmetry has support one.
\end{lemma}
\begin{proof}
If the closed subgroup \(G\le\PU(2)^7\) were infinite, quotients along a
convergent sequence would yield \(e^{iH_n}\in G\) with nonzero traceless
local-sum Hamiltonians \(H_n\to0\); normalizing gives a nonzero local sum
\(H\) commuting with \(P\), forcing \(\CC\) into one energy layer. If any
coefficient of \(H\) vanishes, erasing that site places 50 orthogonal
dimensions in a six-bit layer of size at most 32; otherwise all
coefficients are positive after local bit flips, so reinserting one
erasure places 50 dimensions in an antichain of size at most
\(\binom73=35\), impossible.

If the kernel of \(G\to\PU(\CC)\) were nontrivial, it would contain an
element of prime order \(p\) putting \(\CC\) in one layer. An inactive
site again contradicts \(50>32\). If all sites are active and \(p\) is
odd, two exponents not equal up to sign force \(0,a,b,a+b\) distinct mod
\(p\) (layer size \(\le 32\)), while all exponents equal up to sign give
maximum layer size 43 (\(p=3\)) or 35 (\(p\ge5\)), below 50. For \(p=2\)
on the even-parity layer, \(7-2|x|\) has eigenvalues \(7,3,-1,-5\) with
multiplicities \(1,21,35,7\); since \(|\sum c_i|\le\sqrt{35/59}<1\),
subtracting its compression preserves inertia and bounds the code
dimension by \(1+21=22<25\) \cite{Tiwari}. A one-site symmetry has scalar
compression by \eqref{eq:detect} and therefore lies in the kernel.
\end{proof}

\begin{lemma}[Determinant cutoff]\label{lem:cut}
If a symmetry has prime-power order \(q=p^r\) and support \(h\), then
\(q^2 4^{h+1}\le (h+2)^{h+2}\). In particular \(q\le76\), and every odd
prime order is at most 73.
\end{lemma}
\begin{proof}
By faithfulness, two occupied charges differ by a unit mod \(q\). On the
\(h\) active bits, the corresponding string sets \(A,B\subseteq\{0,1\}^h\)
have intersecting convex hulls (sharing the common bit means, as in
\cite[Lemma III.6]{He}). Fixing anchors \(x\in A,\ y\in B\), pick \(d\ge1\)
independent within-set difference columns spanning \(x-y\) and a nonsingular
\(d\times d\) minor \(M_0\). Cramer's rule expresses \(\det(M_0)(x-y)\)
as an integer combination of zero-charge columns, so \(q\mid\det M_0\).
Forming the \((d+2)\times(d+2)\) matrix of the two anchors and \(d\)
chosen points augmented by a set-indicator bit and an all-ones column,
converting binary entries to \(\pm1\) multiplies the determinant by
\(2^{d+1}\), and Hadamard's inequality yields
\(q^2\le(d+2)^{d+2}/4^{d+1}\le 9^9/4^8<77^2\).
\end{proof}

\subsection{Quantile sieve, support four, and order twelve}

For any integer vector \(b\), \(H_b(x)=\sum_i b_i(2x_i-1)\) compresses on
every occupied sector \(\CC_t\) to the same scalar \(b\cdot c\). If the
ordered eigenvalues of \(H_b\) on \(F_t\) are \(\lambda_1\le\cdots\le\lambda_N\),
dimension counting forces
\begin{equation}\label{eq:quantile}
 \lambda_{d_t}\le b\cdot c\le\lambda_{N-d_t+1}\qquad(d_t>0).
\end{equation}
Using \eqref{eq:quantile} in three integer stages (\file{verify_orders.cpp}):
(i) interval overlap across all unit powers \(u\), enforcing
\(59(2k-B_0)^2\le5\sum b_i^2\) at integer points; (ii) rank-profile
enumeration bounded by capacity, \eqref{eq:edges}, and closed halfspace
counts for all \(b\in[-2,2]^7\) with \(1\le\norm b^2\le11\) (where
\(|b\cdot c|\le\sqrt{55/59}<1\)); and (iii) common-mean intersection over
\(b_i\in[-3,3]\) averaged across equal-exponent classes \(g\) of size
\(m_g\) with class sums \(s_g\), enforcing
\(59\max(0,l,-u)^2\le 5\sum_g s_g^2/m_g\) by Cauchy--Schwarz and
\eqref{eq:means}.

\begin{certificate}[Prime-power and order-12 sieve]\label{cert:sieve}
Over all 15,792,961 normalized tuples for odd primes through 73, 9, 16,
and conditional order 12 (Table~\ref{tab:sieve}), only order three
survives, with supports 4, 6, 7 (counts 10, 28, 16).
\end{certificate}

\begin{table}[!htbp]
\centering\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Order & Tuples & Interval pass & Classes & Profiles & Final\\
\midrule
3 & 5 & 3 & 3 & 54 & 54\\
5 & 22 & 7 & 4 & 302 & 0\\
7 & 64 & 17 & 7 & 1 & 0\\
9 & 175 & 40 & 19 & 9 & 0\\
11 & 406 & 34 & 8 & 0 & 0\\
13 & 840 & 38 & 8 & 0 & 0\\
16 & 2,508 & 717 & 404 & 0 & 0\\
17 & 2,508 & 6 & 1 & 0 & 0\\
Primes 19--73 & 15,786,200 & 0 & 0 & 0 & 0\\
12 (conditional) & 233 & 91 & 65 & 0 & 0\\
\midrule
Total & 15,792,961 & 953 & 519 & 366 & 54\\
\bottomrule
\end{tabular}
\caption{Prime-power and conditional order-12 finite sieve (\file{verify_orders.cpp}).}
\label{tab:sieve}
\end{table}

\begin{lemma}\label{lem:four}
An element of order three cannot have support four.
\end{lemma}
\begin{proof}
Reflect active bits so charge is active weight mod 3, with common mean
\(s\) (\(|s-2|\le\sqrt{5/59}<1\)). Let \(d,e,f\) be the ranks on weights
\(\{0,3\},\{1,4\},\{2\}\), and \(A_v:\C^{d_t}\to\C^8\) the encoder block
on active string \(v\). Then \(A_{0000}^\dagger A_{0000}=\alpha I_d\) and
\(A_{1111}^\dagger A_{1111}=\beta I_e\) with \(\alpha=1-s/3,\ \beta=(s-1)/3\),
\(\alpha+\beta=2/3\), \(d,e\le8\), \(4f\le48\), so \(d+e\ge13\) and
\(d,e\ge5\). Setting \(H=A_{0000}A_{0000}^\dagger/\alpha\) (rank \(d\)),
erasing an inactive site with marginal eigenvalues \(p,1-p\) gives
\(\alpha(H_{00}/p+H_{11}/(1-p))\preceq I_4\). With \(x=\Tr H_{00}\in[d-4,4]\),
\begin{equation}\label{eq:trace4}
 4\ge\alpha\!\left(\frac xp+\frac{d-x}{1-p}\right)
  \ge\alpha(\sqrt x+\sqrt{d-x})^2\ge\alpha(2+\sqrt{d-4})^2,
\end{equation}
and similarly for \(\beta,e\). If \(d,e\le7\) then
\(\alpha+\beta\le 4/(2+\sqrt3)^2+4/(2+\sqrt2)^2<400/37^2+100/17^2<2/3\).
If \(d=8\) (after reflecting all four bits if needed), each weight-three
block has Gram \((s/3-p_j)I_8\), a scalar multiple of a square unitary,
forcing the maximally mixed sector state to reduce to \(I_8/8\) on the
inactive sites and hence \(p=1/2\). Then \eqref{eq:trace4} gives
\(\alpha+\beta\le 2/8+2/5=13/20<2/3\), contradiction.
\end{proof}

By Lemma~\ref{lem:four}, every order-three element has support at least
six. For any element of order 12, its fourth power has support \(\ge6\)
and its sixth power has support \(\ge2\), so at least one exponent is
coprime to 12; the 233 conditional tuples in Table~\ref{tab:sieve} leave
zero survivors. Furthermore, any Sylow \(3\)-subgroup \(T_3\le G\) has
cyclic projections of order dividing 3 in \(\SO(3)\), embedding \(T_3\)
into \(\F_3^7\) with Hamming weight \(\ge6\) on nonzero vectors; two
independent vectors would give \(8\cdot 6=48>7\cdot 6=42\) nonzero
coordinates, so \(|T_3|\le3\).

\section{Exact exclusion of projective order six}\label{sec:order6}

We now remove order six from Theorem~\ref{th:symmetry}, without assuming
purity.

\subsection{Two-site parity forces a \texorpdfstring{\(13+12\)}{13+12} split}

\begin{lemma}[Two-site parity split]\label{lem:parity}
Let \(P\) be a genuine \(((7,25,2))_2\) code projector commuting with a
two-site product Pauli \(Z_iZ_j\). Then the two eigenspaces of \(Z_iZ_j\)
on \(\CC\) have dimensions \(13\) and \(12\), and every single-site Pauli
on sites \(i\) and \(j\) has zero compression scalar.
\end{lemma}
\begin{proof}
Both parity sectors must be occupied: otherwise erasing a third site
would embed 50 orthogonal dimensions inside a 32-dimensional space. On
the even sector the compressions of \(Z_i,Z_j\) agree, while on the odd
sector they are opposite; hence \(c_{Z_i}=c_{Z_j}=0\). Transverse Paulis
at sites \(i,j\) interchange the two sectors, so \(c_{X_i}=c_{Y_i}=c_{X_j}=c_{Y_j}=0\).

Each sector of dimension \(r\) therefore has an encoder
\(u\mapsto(\ket{b_0}Fu+\ket{b_1}Gu)/\sqrt2\), where \(b_0,b_1\) are its
two bit patterns on \((i,j)\) and \(F,G:\C^r\to\C^{32}\) are isometries.
Applying the off-diagonal matrix units at sites \(i,j\) shows that the
joint spans \(S_+=\ran F_++\ran G_+\) and \(S_-=\ran F_-+\ran G_-\) of
opposite sectors are orthogonal inside \(\C^{32}\). Put \(L=FF^\dagger\),
\(M=GG^\dagger\), \(N=FG^\dagger\), and \(d=\Tr(LM)\). Since
\(\dim S_++\dim S_-\le 32\) and \(\dim S_-\ge 25-r\), we have
\(\dim S_+\le r+7\), so \(d\ge\dim(\ran F\cap\ran G)\ge 2r-(r+7)=r-7\).

Use unnormalized Hilbert--Schmidt norms \(\norm{\cdot}\), subscript \(w\)
for the five-site Pauli weight shell, and spin transpose
\(\theta(A)=Y^{\otimes5}A^\T Y^{\otimes5}\). Note that even for
non-Hermitian \(A\), \(\ip{A}{\theta A}=\sum_{w=0}^5(-1)^w\norm{A_w}^2\).
Define
\[
 H_w=\tfrac12(\norm{L_w}^2+\norm{M_w}^2)+\norm{N_w}^2,\qquad
 E_*=16H_1+8H_2+8H_3,\qquad R=\sum_{E\in\EE_{\rm rest}}c_E^2,
\]
where \(\EE_{\rm rest}\) is the set of 15 one-site Paulis on the five
remaining sites. From \(F^\dagger EF+G^\dagger EG=2c_EI_r\) and
\(f(A):=\sum_{E\in\EE_{\rm rest}}\Tr(A^\dagger EAE)\) we obtain
\[
 2rR=\tfrac12\big(f(L)+f(M)\big)+f(N).
\]
Since Pauli conjugation by \(\EE_{\rm rest}\) has shell eigenvalues
\(15-4w=-3+2(-1)^w+(16,16,8,8,0,0)_w\),
\[
 f(A)=-3\norm A^2+2\ip{A}{\theta A}+16(\norm{A_0}^2+\norm{A_1}^2)+8(\norm{A_2}^2+\norm{A_3}^2).
\]
For the non-Hermitian cross term \(N=FG^\dagger\), write
\(X_1=F^\dagger Y^{\otimes5}\overline G\) and
\(X_2=F^\T Y^{\otimes5}G\). Because \(\overline{Y^{\otimes5}}=-Y^{\otimes5}\),
we have \(X_2=-\overline{X_1}\) and
\(\norm{X_1}^2=\norm{X_2}^2=\Tr(L\,\theta M)\), so Cauchy--Schwarz gives
\[
 \ip{N}{\theta N}=\Tr(G F^\dagger Y^{\otimes5}\overline G F^\T Y^{\otimes5})
 =\Tr(X_1X_2^\T)\ge -\norm{X_1}\norm{X_2}=-\Tr(L\,\theta M).
\]
Using \(\tfrac12\ip{L}{\theta L}+\tfrac12\ip{M}{\theta M}-\Tr(L\,\theta M)
=\tfrac12\ip{L-M}{\theta(L-M)}\ge -\tfrac12\norm{L-M}^2=-r+d\), together
with \(\norm L^2=\norm M^2=\norm N^2=r\) and
\(\norm{L_0}^2=\norm{M_0}^2=r^2/32\), we arrive at
\begin{equation}\label{eq:parityineq}
 2rR\ge \frac{r^2}{2}-8r+2d+16\norm{N_0}^2+E_*.
\end{equation}
On shell one, \(\Tr((L+M)E)=2rc_E\) and Cauchy--Schwarz yield
\(H_1\ge\tfrac14\norm{(L+M)_1}^2\ge r^2R/32\), hence \(E_*\ge 16H_1\ge r^2R/2\).
Combining with \(d\ge r-7\) gives
\[
 \left(2r-\frac{r^2}{2}\right)R\ge \frac{r^2}{2}-6r-14+16\norm{N_0}^2
 =\frac{(r-14)(r+2)}{2}+16\norm{N_0}^2.
\]
For \(r\ge15\), the left side is nonpositive while the right side is
strictly positive. At \(r=14\), equality forces \(R=E_*=\norm{N_0}=0\)
and \(d=7\). Identifying \(\{b_0,b_1\}\) with an auxiliary qubit gives
the six-qubit rank-14 projection
\(\Omega=\tfrac12\bigl(\begin{smallmatrix}L&N\\N^\dagger&M\end{smallmatrix}\bigr)\)
whose nonconstant Pauli components all have rest weight at least four.
Thus \(\Tr_{jk}\Omega=(14/16)I_{16}\) for every distinct pair of rest
sites \(j,k\). Since \(R=0\), site \(j\) is pure, so its two orthogonal
rank-14 conditional images leave a complementary projection
\(Q_j=I_{32}-2\Tr_j\Omega\) of rank \(32-28=4\). Yet
\(\Tr_k Q_j=2I_{16}-2\Tr_{jk}\Omega=I_{16}/4\) has rank 16, contradicting
\(\rank(\Tr_k Q_j)\le 2\rank(Q_j)=8\). Hence \(r\in\{12,13\}\).
\end{proof}

\subsection{Finite sieve and exclusion of \texttt{1122222}}

Normalize an order-six symmetry \(U\) by site permutations, local bit
flips, and unit powers to sorted exponents \(a\in\{0,1,2,3\}^7\) with
\(\gcd(6,a_1,\ldots,a_7)=1\). By Lemma~\ref{lem:finitefaith} and
Lemma~\ref{lem:four}, \(U^3\) acts on at least two sites (at least two
odd \(a_i\)) and \(U^2\) acts on at least six sites (at least six
\(a_i\not\equiv0\bmod3\)). This leaves 17 canonical signatures. Applying
the exact integer quantile sieve of Section~\ref{sec:sieve}
(\file{verify_symmetry_v2.py} and the independent C++ implementation
\file{verify_orders_6_8.cpp}) leaves exactly two signatures:
\begin{itemize}
\item \texttt{1122222}: 4 refined profiles, of which only
\((d_0,\ldots,d_5)=(9,2,2,8,2,2)\) satisfies the \(13+12\) parity split
of Lemma~\ref{lem:parity}.
\item \texttt{1222223}: 692 refined profiles, of which 266 satisfy the
\(13+12\) split.
\end{itemize}
In both signatures \(U^3\) is a two-site product Pauli.

\begin{proposition}\label{prop:1122222}
Signature \texttt{1122222} is impossible.
\end{proposition}
\begin{proof}
In the unique surviving profile \((9,2,2,8,2,2)\), the even parity sector
(rank 13) has \(F_+,G_+\) mapping into the five-bit weight-residue fibers
\(H'_0,H'_1,H'_2\) (mod 3) with multiplicities \((9,2,2)\) and \((2,2,9)\)
respectively. Hence \(\dim(\ran F_+\cap\ran G_+)\le 2+2+2=6\), so
\(\dim S_+\ge 26-6=20\). Since \(S_-\perp S_+\) inside \(\C^{32}\) and
\(\dim\ran F_-=\dim\ran G_-=12\), we must have \(\ran F_-=\ran G_-=S_-\)
of dimension 12.

On \(S_-\), the operator \(W=G_-F_-^\dagger\) is unitary and commutes
with the five-site order-three rotation \(R_3=\diag(1,\omega^2)^{\otimes5}\)
because both odd patterns \(01,10\) carry the same charge \(1\bmod6\).
For every one-site Pauli \(E\) on the five rest sites,
\(F_-^\dagger EF_-+G_-^\dagger EG_-=2c_EI_{12}\) implies that the
compression of \(E-c_EI\) to \(S_-\) anticommutes with \(W\). Because
\(W\) is unitary, no eigenvalue \(\lambda\in U(1)\) equals \(-\lambda\).
Partition the spectrum of \(W\) into eigenvalues in \([0,\pi)\) and
\([\pi,2\pi)\), giving an orthogonal decomposition \(S_-=S_1\oplus S_2\)
into two \(R_3\)-invariant subspaces with \(\dim S_1+\dim S_2=12\). Every
\(E-c_EI\) maps \(S_1\) into \(S_2\) and vice versa, so both \(S_1\) and
\(S_2\) are five-qubit distance-two codes invariant under \(R_3\).

For any five-qubit \(((5,k,2))_2\) code with \(X=32P/k\) and normalized
weight masses \(A_w\), the Rains identities \(\sum A_w=32/k\) and
\(\sum(15-4w)A_w=(32/k)A_1\) yield
\begin{equation}\label{eq:rains5}
 3\cdot\frac{32}{k}-16=\left(16-\frac{32}{k}\right)A_1+8(A_2+A_3)+2S,
\end{equation}
which rules out \(k\ge7\) (forcing \(\dim S_1=\dim S_2=6\)) and at \(k=6\)
forces \(A_1=A_2=A_3=S=0\). On a pure \(R_3\)-invariant \(((5,6,2))_2\)
code with projector \(Q\), every weight-residue sector has mean weight
\(5/2\). Since \(w=0\) and \(w=5\) are one-dimensional strings, the
weight-0 and weight-2 mod 3 sectors each have rank at most 1 (as
\(5/2\) requires positive weight on \(w=0\) or \(w=5\) respectively), and
erasing one site bounds adjacent sector rank sums by \(5,5,6\). The unique
rank tuple is \((1,4,1)\). By mean weight \(5/2\) on each sector, the six
diagonal weight-layer masses are \((1/6,2,5/6,5/6,2,1/6)\), giving
\(\Tr(Q(\sum_{j=1}^5 Z_j)^2)=\sum_{i=0}^5 m_i(5-2i)^2=46\). Yet
\(A_2=0\) forces \(\Tr(Q(\sum Z_j)^2)=6\cdot5=30\), a contradiction.
\end{proof}

\subsection{Exclusion of \texttt{1222223}}

\begin{proposition}\label{prop:1222223}
Signature \texttt{1222223} is impossible.
\end{proposition}
\begin{proof}
Order the two odd exponents as \(1,3\), with patterns \(00,11\) on the
even side and \(01,10\) on the odd side. Let \(H'_t\) (\(t\in\Z/3\Z\)) be
the five-bit spaces of Hamming weight \(t\bmod3\), of dimensions
\(11,10,11\). On either parity side, write \((a,b,c)\) for the three
sector ranks \((d_0,d_2,d_4)\) or \((d_3,d_5,d_1)\), with isometries
\(F_j:\C^{r_j}\to H'_j\) and \(G_j:\C^{r_j}\to H'_{j+1}\) (cyclic
indices). Let \(s\) be the common mean five-bit weight and \(\Lambda_\ell\)
the exact weight-\(\ell\) projector.

Inside \(H'_1\) (weights \(\{1,4\}\)), expressing weight on the two
sectors gives
\[
 G_0^\dagger\Lambda_4G_0=\frac{2s-4}{3}I_a+F_0^\dagger\Lambda_0F_0,\qquad
 F_1^\dagger\Lambda_4F_1=\frac{2s-3}{3}I_b-G_1^\dagger\Lambda_5G_1.
\]
On \(I_{01}:=\ran G_0\cap\ran F_1\), the two rank-at-most-one terms
(supported on the single strings \(0^5\) and \(1^5\)) sum to
\(\tfrac13 I_{I_{01}}\), forcing \(\dim I_{01}\le 2\). Hence
\(\dim(\ran G_0+\ran F_1)\ge a+b-2\) on each side. Since
\(S_+\perp S_-\) inside \(H'_1\) (\(\dim H'_1=10\)), summing over both
sides gives \((a_++b_+-2)+(a_-+b_--2)\le 10\), i.e.\ \(c_++c_-\ge11\).
Conversely, \(\ran F_{2,+}\perp\ran F_{2,-}\) inside \(H'_2\)
(\(\dim H'_2=11\)) gives \(c_++c_-\le11\). Therefore \(c_++c_-=11\), both
intersections have dimension 2, each rank-1 correction has trace at least
\(1/3\), \(\ran F_{2,+}\oplus\ran F_{2,-}=H'_2\), and similarly
\(\ran G_{2,+}\oplus\ran G_{2,-}=H'_0\). Since \(H'_2\) and \(H'_0\) are
bitwise complements of each other, averaging every individual rest bit
over the two rank-\(c\) sectors yields mean \(1/2\). Transverse one-site
means vanish by the phase action of \(U\), and the two odd sites are
unbiased by Lemma~\ref{lem:parity}. Thus the code is \emph{pure}
(\(s=5/2,\ R=0\)).

Restrict now to the rank-13 side, so \(a+b+c=13\). By the finite
subspace bounds \(2\le a,b\le c\le 9\). Since \(\ran F_0\subseteq\ran G_2\)
and \(\ran G_1\subseteq\ran F_2\) inside the filled spaces and
\(\dim I_{01}=2\), the overlap satisfies \(d=\Tr(LM)\ge a+b+2=15-c\).
Inserting \(r=13, R=0\) into \eqref{eq:parityineq} gives
\begin{equation}\label{eq:Eupper}
 E_*\le 8\cdot13-\frac{13^2}{2}-2(15-c)=2c-\frac{21}{2}.
\end{equation}
Define
\begin{align*}
 u&=\Tr(F_0^\dagger\Lambda_0F_0),\qquad
 v=\Tr(G_1^\dagger\Lambda_5G_1),\qquad
 t=\Tr(G_2^\dagger\Lambda_0G_2)=\Tr(F_2^\dagger\Lambda_5F_2),\\
 w&=\frac{u+v}{2},\qquad z=2t-w.
\end{align*}
The equality defining \(t\) follows from \(s=5/2\); the subspace
inclusions yield \(t\ge u,v\ge1/3\), so \(w,z\ge1/3\). The exact
weight-layer mass vectors of \(L\) and \(M\) are
\[
 (u,\;b/3+v,\;c-t,\;a-u,\;2b/3-v,\;t),\qquad
 (t,\;2a/3-u,\;b-v,\;c-t,\;a/3+u,\;v).
\]
Writing \(f_j,g_j\) for their sums of traces against weight-\(j\)
\(Z\)-products, the binomial transform gives (checked symbolically by
exact interpolation in \file{verify_symmetry_v2.py})
\begin{align*}
 h_1&=\frac{f_1-g_1}{2}=2c-13-3z+9w,\qquad
 h_2=\frac{f_2+g_2}{2}=-2c+6z+18w,\\
 h_3&=\frac{f_3-g_3}{2}=\frac{52-10c}{3}-4z.
\end{align*}
By Cauchy--Schwarz, \(H_j\ge h_j^2/(32\binom5j)\). For \(c=8\),
\[
 E_*-\frac{11}{2}\ge \frac{h_1^2}{10}+\frac{h_2^2+h_3^2}{40}-\frac{11}{2}
 =\frac{51}{220}+\frac95\!\left(w-\frac13\right)+\frac{81}{5}\!\left(w-\frac13\right)^2
 +\frac{11}{5}\!\left(z-\frac{71}{66}\right)^2>0,
\]
contradicting \eqref{eq:Eupper}.

For the remaining values of \(c\), observe that \(\Tr N=0\) because each
\(F_jG_j^\dagger\) maps \(H'_{j+1}\) into the orthogonal fiber \(H'_j\).
Thus the rest-weight-zero part of the six-qubit rank-13 projection
\(\Omega\) is \((13/64)I_{64}\). For distinct rest sites \(i,j\), set
\(B_{ij}=I_{16}-\Tr_{ij}\Omega=\tfrac12\Tr_jQ_i\), where
\(Q_i=I_{32}-2\Tr_i\Omega\) is a rank-6 projection, so \(\Tr B_{ij}=3\)
and \(\rank B_{ij}\le 12\). Let \(m\) be the mean of \(\Tr(B_{ij}^2)\)
over distinct pairs. By Cauchy--Schwarz, \(m\ge 3^2/12=3/4\). Since the
rest weight-\(j\) shell of \(\Omega\) has squared norm \(H_j/2\), tracing
two sites multiplies surviving squared norms by 4 and counts weight \(j\)
with multiplicity \(\binom{5-j}{2}\); summing over all 10 unordered pairs
gives
\begin{equation}\label{eq:Em}
 E_*=\frac{40}{3}\!\left(m-\frac{9}{16}\right)+\frac{16}{3}H_3.
\end{equation}
Thus \(E_*\ge\tfrac{40}{3}(\tfrac34-\tfrac{9}{16})=\tfrac52\),
immediately excluding \(c\le 6\) by \eqref{eq:Eupper}.

Label the auxiliary bit 1 for \(F\) and 0 for \(G\). The effective
six-qubit order-3 symmetry has all exponents 1 and code-sector ranks
\((c,a,b)\). Erasing a rest site \(i\) leaves \(Q_i\) with mod-3 charge
ranks \((r_0,r_1,r_2)=(11-c-a,10-a-b,11-b-c)=(b-2,c-3,a-2)\). Let \(h\)
be the average mass of \(B_{ij}\) on charge 2 of the four remaining bits.
Counting deletions of two out of five rest bits in the two layer rows
gives \(h=\tfrac{11}{4}-\tfrac{7c}{20}+\tfrac{3z}{10}\).
\begin{itemize}
\item If \(c=9\), then \(a=b=2\), so \(r_0=r_2=0\) and \(h=0\), forcing
\(z=4/3\), \(h_3=-18\), and \(E_*\ge\tfrac52+18^2/60=\tfrac{79}{10}>\tfrac{15}{2}\),
contradicting \eqref{eq:Eupper}.
\item If \(c=7\), then \(r_0+r_2=2\). For fixed \((i,j)\), write \(x_t\)
for the mass of the charge-\(t\) block of \(Q_i\) on bit \(j=0\). Dropping
nonnegative cross traces between positive operators,
\[
 \Tr(B_{ij}^2)\ge\sum_{r_t>0}\frac{x_t^2+(r_t-x_t)^2}{4r_t}
 =\frac34+\sum_{r_t>0}\frac{(x_t-r_t/2)^2}{2r_t}.
\]
The charge-2 mass of \(B_{ij}\) is \((x_2+r_0-x_0)/2\). Applying
Cauchy--Schwarz over \(t\in\{0,2\}\) (with \(r_0+r_2=2\)) and Jensen over
all ordered pairs \((i,j)\) yields \(m\ge\tfrac34+(h-\tfrac12)^2\). By
\eqref{eq:Em},
\[
 E_*-\frac72\ge\frac52+\frac{(6+4z)^2}{60}+\frac{40}{3}\!\left(\frac15-\frac{3z}{10}\right)^2-\frac72
 =\frac{4}{135}+\frac{8}{45}\!\left(z-\frac13\right)+\frac{22}{15}\!\left(z-\frac13\right)^2>0,
\]
contradicting \eqref{eq:Eupper}.
\end{itemize}
All values of \(c\) are excluded.
\end{proof}

\section{Order-eight purity forcing and the Clifford-hierarchy dichotomy}\label{sec:order8}

\subsection{Order-eight sieve and purity forcing}

Normalize an order-eight element to sorted exponents \(a\in\{0,\ldots,4\}^7\)
with \(\gcd(8,a_1,\ldots,a_7)=1\) and at least two odd exponents (since
\(U^4\) cannot have support one). Up to odd powers of the generator there
are 136 canonical signatures. Both \file{verify_symmetry_v2.py} and the
C++ sieve \file{verify_orders_6_8.cpp} yield exactly three surviving
signatures (Table~\ref{tab:ord8}): all 84 post-parity profiles have
\(U^4\) supported on two odd sites and force ranks \((3,3,3,3)\) on the
four charges of the rank-12 side.

\begin{table}[!htbp]
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Canonical signature & Refined profiles & Post-parity (\(13+12\)) & Rank-12 charges\\
\midrule
\texttt{1122444} & 134 & 26 & even (\(0,2,4,6\))\\
\texttt{1222344} & 134 & 26 & even (\(0,2,4,6\))\\
\texttt{1223444} & 148 & 32 & odd (\(1,3,5,7\))\\
\midrule
Total & 416 & 84 & all \((3,3,3,3)\)\\
\bottomrule
\end{tabular}
\caption{Surviving order-eight signatures and post-parity counts
(\file{verify_symmetry_v2.py}, \file{verify_orders_6_8.cpp}).}
\label{tab:ord8}
\end{table}

\begin{proposition}[Order-eight purity forcing]\label{prop:purity8}
Every genuine \(((7,25,2))_2\) code admitting a local product symmetry of
projective order eight is pure.
\end{proposition}
\begin{proof}
Within each parity sector of \(U^4\), merge the two odd sites (exponents
\(1,a\)) into an auxiliary bit as in Lemma~\ref{lem:parity}. Subtracting
the common phase and halving all exponents converts the sector into an
order-four symmetry with auxiliary exponent \((1+a)/2\) on the even side
(patterns \(00,11\)) and \((a-1)/2\) on the odd side (patterns \(10,01\)),
and halved exponents on the five rest sites. The auxiliary \(Z\) has zero
compression scalar; auxiliary \(X,Y\) are \emph{not} assumed detectable.

In all three signatures, the rank-12 side carries the effective order-4
exponent multiset \(\{1,1,1,2,2,2\}\), split into triples \(A\) (primitive) and
\(B\) (exponent 2). At least two sites of \(A\) are physical rest sites,
so their single-qubit matrix units are detected and nonzero charge
transitions have zero compression. In this section write signed bits
\(s_i=(-1)^{x_i}\) and means \(c_i=\Tr(PZ_i)/25\). On a fixed charge
space, the parity of \(A\) is fixed, so the four allowed \(A\)-patterns
form a sign tetrahedron with indicator
\(\dyad{x}_A=\tfrac14(I+s(x)\cdot Z_A)\). The encoder block over pattern
\(x\) is therefore \(\sqrt{p_x}\,U_x\), where
\(p_x=(1+s(x)\cdot c_A)/4>0\) (as \(\norm{c_A}_1\le\sqrt{3\cdot5/59}<1\))
and \(U_x:\C^3\to\C^4\) is an isometry into the prescribed four-dimensional
parity space of \(B\).

Raise a detected physical bit \(j\in A\) from \(0\) to \(1\). Between
charge \(t\) and \(t+1\), two patterns contribute to the vanishing
compression of \(\ket1\bra0_j\), giving
\[
 \sqrt{p_x p_{x+e_j}}\,U_{x+e_j}^\dagger U_x
 +\sqrt{p_{x'}p_{x'+e_j}}\,U_{x'+e_j}^\dagger U_{x'}=0.
\]
Two three-dimensional subspaces in \(\C^4\) intersect nontrivially, so
both unscaled products have operator norm 1. Equating squared operator
norms yields \((1+u)^2-c_j^2=(1-u)^2-c_j^2\), where
\(u=\sum_{i\in A\setminus\{j\}}s_i(x)c_i\), hence \(u=0\). As both
parities of \(t\) occur, both means in \(A\setminus\{j\}\) vanish.
Repeating with a second physical site in \(A\) gives \(c_A=0\). By the
common marginal property, these zero means also hold on the rank-13 side.

On the rank-13 side, erasing any rest site of effective exponent 2 bounds
each parity pair of effective order-4 charge ranks by 8, so the other
parity pair sums to at least 5:
\begin{itemize}
\item For \texttt{1122444} (effective exponents \((0;1,1,2,2,2)\)) and
\texttt{1223444} (effective exponents \((2;1,1,2,2,2)\)), pick an even
(respectively odd) charge of rank at least 3. Its two allowed patterns on
the two primitive rest bits have opposite parities on the last triple,
and each map has squared Gram \(I/2\) (using \(c_A=0\) and zero auxiliary
mean). For any sign triple \(s\) of positive sign product,
\(s\cdot Z_{\rm last}\) equals \(4\Pi_s-I\) on one parity and
\(I-4\Pi_{-s}\) on the other. Compressing to the chosen charge space
yields a scalar operator equal to a difference of two positive operators,
each of rank at most 2 (at most two states on the remaining two
distinguishing bits). On dimension \(\ge3\) a nonzero scalar would force
one summand to have rank \(\ge3\), impossible. Since the four such sign
triples span \(\RR^3\), all three remaining means vanish.
\item For \texttt{1222344}, the rank-13 side (mod-8 odd charges
\(1,3,5,7\)) has effective order-4 exponents \((1;1,1,1,2,2)\) with
effective charges \(t=(c-1)/2\in\{0,1,2,3\}\). The first four bits
(including the auxiliary bit) have zero means. In an \emph{odd} effective
charge \(t\in\{1,3\}\) (ranks \(d_1,d_3\)), the four-bit weight of the
first four bits is \(1\) or \(3\), so both weight layers have probability
\(1/2\) and dimension \(\binom41=\binom43=4\), corresponding to opposite
parities of the last two detected bits. Each of the four patterns \(x\)
on the last pair thus has squared Gram \(p_xI_{d_t}\) with
\(p_x=(1+s(x)\cdot c_{\rm last})/4>0\), yielding an isometry
\(U_x^{(t)}:\C^{d_t}\to\C^4\) into a four-dimensional weight layer.
Because each \(U_x^{(t)}\) is an isometry into \(\C^4\), we have the
explicit upper bounds \(d_1\le4\) and \(d_3\le4\); combined with
\(d_1+d_3\ge5\), this forces
\begin{equation}\label{eq:minorbound}
 1\le d_1\le 4,\qquad 1\le d_3\le 4,\qquad d_1+d_3\ge 5
\end{equation}
(also verified directly across all 26 profiles in \file{verify_symmetry_v2.py}).
Hence both odd-charge subspaces are nonzero and their ranges in any
common four-dimensional weight layer intersect nontrivially. Raising
either of the last two detected bits between charges \(t=1\) and \(t=3\)
invokes the same two-term operator-norm equality, forcing the other bit's
mean to vanish.
\end{itemize}
Because all seven original exponents are nonzero, every transverse local
Pauli mean vanishes by phase equivariance, and the two odd sites are
unbiased by Lemma~\ref{lem:parity}. Thus the code is pure.
\end{proof}

\subsection{Diagonal subgroup and unified-basis Clifford-hierarchy proof}

\begin{lemma}[Unique diagonal involution]\label{lem:joint8}
In an eigenbasis of an order-eight element \(U\in G\), the only
nonidentity diagonal involution in \(G\) is \(U^4\).
\end{lemma}
\begin{proof}
Another diagonal involution corresponds to a binary mask
\(b\in\{0,1\}^7\) with neither \(b\) nor \(b\oplus p\) zero or of weight
1 (where \(p\) is the mask of \(U^4\)). No site with exponent 4 can lie
in \(b\), since multiplying \(U\) by that involution would yield an
order-eight symmetry with an inactive site, contradicting
Table~\ref{tab:ord8}. Up to permuting equal-exponent sites and replacing
\(b\) by \(b\oplus p\), exactly 11 equivalence classes \((a,b)\) remain
across the three order-eight signatures. Splitting each sector by
\(b\)-parity and enforcing the exact short-normal halfspace bounds,
single-site erasure inequalities, and Lemma~\ref{lem:parity} when
\(|b|=2\) leaves zero surviving joint profiles in all 11 classes
(\file{verify_symmetry_v2.py}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:symmetry}]
Finiteness, faithfulness, and order-3 support \(\ge6\) with \(|T_3|\le3\)
were proved in Section~\ref{sec:sieve}; order-six exclusion and the
\(13+12\) parity split are Lemma~\ref{lem:parity} and
Propositions~\ref{prop:1122222}--\ref{prop:1222223}. Solvability follows
from \(|G|=2^a3^b\) (\(b\le1\)): the action on cosets of a Sylow
\(2\)-subgroup has image in \(S_3\) and kernel in a \(2\)-group.

For (c) and (d), consider the seven coordinate projections
\(\pi_j:G\to\PU(2)\simeq\SO(3)\). Each \(\pi_j(G)\) is a finite subgroup
of \(\SO(3)\) whose element orders divide element orders of \(G\), hence
lie in \(\{1,2,3,4,8\}\). By the classification of finite subgroups of
\(\SO(3)\) \cite[Chapter 6]{Artin}, each \(\pi_j(G)\) is conjugate in
\(\SO(3)\) to one of
\(\{C_1,C_2,C_3,C_4,C_8,D_2,D_3,D_4,D_8,A_4,S_4\}\).
\begin{itemize}
\item \emph{Case 1: \(G\) contains an element \(U\) of order eight.}
Proposition~\ref{prop:purity8} forces purity. On the two odd-exponent
sites of \(U\), the projection \(\pi_j(G)\) contains an element of order
8, so \(\pi_j(G)\) is conjugate to \(C_8\) or \(D_8\) (order 8 or 16,
coprime to 3). Any order-three element of \(G\) would therefore project
trivially on both sites, giving support at most 5 and contradicting
Lemma~\ref{lem:four}. By Cauchy's theorem \(G\) is a finite \(2\)-group
of exponent 8. Consequently every \(\pi_j(G)\) is a finite \(2\)-subgroup
of \(\SO(3)\) of exponent dividing 8, hence conjugate in \(\SO(3)\) by a
single rotation \(R_j\) (independent of \(g\in G\)) into
\(D_8=\pi(\langle T,X\rangle)\). Lifting \(R_j\) to \(V_j\in\SU(2)\)
places all of \(VGV^\dagger\) inside \(\pi(\langle T,X\rangle)^{\otimes7}\).
Since \(T^mX^a\) conjugates single-qubit Paulis to single-qubit Cliffords
(\(TXT^\dagger=(X+Y)/\sqrt2\in\CC_2^{(1)}\)), every element lifts into
\(\CC_3^{(7)}\). Moreover, the subgroup diagonal in an eigenbasis of
\(U\) is an abelian \(2\)-group of exponent 8 with a unique involution
(Lemma~\ref{lem:joint8}), hence cyclic of order 8.
\item \emph{Case 2: \(G\) contains no element of order eight (including
all impure codes).} Every \(\pi_j(G)\) has element orders in
\(\{1,2,3,4\}\), ruling out \(C_8\) and \(D_8\). Every remaining group in
\(\{C_1,\ldots,C_4,D_2,D_3,D_4,A_4,S_4\}\) embeds into the octahedral
group \(O\simeq S_4=\pi(\CC_2^{(1)})\) via a single rotation
\(R_j\in\SO(3)\) per site. Lifting \(R_j\) to \(V_j\in\SU(2)\) puts the
entire group \(VGV^\dagger\) into \(\pi(\CC_2^{(1)})^{\otimes7}\), so
every element lifts to a product of literal single-qubit Clifford gates
in \(\CC_2^{(7)}\). \qedhere
\end{itemize}
\end{proof}

\section{Single-orbit factorization and four-copy closure}\label{sec:closure}

Before ascending to degree six, we explain precisely why the version-one
witness fails a nonlinear single-code test and why no four-copy operator
inequality on \((P,Q)\) alone can overcome the degree-eight encoding lift.

\subsection{Nonlinear single-orbit weight-mass factorization}

For any single genuine code projector \(P\), the Pauli weight masses
\(A_w=\sum_{\wt(a)=w}x_a^2\) are invariant under local rotations and site
permutations. Averaging \(P^{\otimes4}\) over the symmetry group
therefore preserves the rank-one covariance identity
\begin{equation}\label{eq:rank1W}
 W_{ij}:=\LL(A_iA_j)=\LL(A_i)\LL(A_j)\qquad(0\le i,j\le 7).
\end{equation}
This is a \emph{single-orbit} necessary condition (not valid for convex
mixtures of codes with different weight enumerators). Evaluating
\(W_{22}-\LL(A_2)^2\) directly on our version-one certificates
(\file{verify_symmetry_v2.py}) gives exact strictly positive variances
\begin{align*}
 \mathrm{Var}_{\file{quartic}}(A_2)
 &=\frac{119909913323070591}{1600000000000000000000},\\
 \mathrm{Var}_{\file{logical-eight}}(A_2)
 &=\frac{7991580783813565071}{160000000000000000000000},
\end{align*}
refuting both version-one rays as single-code orbits, whereas Rains's
genuine \(K=24\) code satisfies \eqref{eq:rank1W} identically.

Fixing the pure weight means of \file{logical-eight.json.gz} and
re-solving under all 64 equations \eqref{eq:rank1W} produces the exact
pure four-copy tensor \file{factorized.json.gz} (2,129 orbits,
\(N=24192\cdot10^{24}\)). Solving similarly at uniform site bias
\(A_1=1/1000\) (\(r_i=\norm{\vec c_i}^2=1/7000\) on every site, with all
single-orbit products fixing \(r_i\) imposed) produces the exact biased
four-copy tensor \file{uniform.json.gz} (2,339 orbits,
\(N=1862784\cdot10^{24}\)). Both pass all 2,220 KL contractions, exact
rank-one \(W_{ij}\), and all 918 blocks (17,136 rows) of the degree-eight
encoding lift (\file{standalone.py}), with positive-pivot counts
\(1169,2326,2288,2480,2318,2282\) (pure, total 12,863) and
\(1211,2372,2327,2480,2318,2282\) (biased, total 12,990).

\subsection{Why four-copy operator positivity cannot break degree-eight lifts}

\begin{proposition}[Closure of four-copy positivity under degree-eight encoding SOS]\label{prop:fourcopy}
Let \(\LV\) be any degree-eight encoding pseudoexpectation inducing a
projector functional \(\LL\), and let \(Q=J\overline P J^\dagger\). For
\emph{every} positive semidefinite operator \(A\succeq0\) on
\(\HH^{\otimes4}\)---including all \(S_4\) Schur--Weyl / immanant
projectors and Rains four-copy unitary invariants---and every integer
\(0\le k\le 4\),
\[
 \LL\!\left[\Tr\!\big(A\,(P^{\otimes k}\otimes Q^{\otimes(4-k)})\big)\right]\ge 0.
\]
\end{proposition}
\begin{proof}
Under \(P=VV^\dagger\) and \(Q=(J\overline V)(J\overline V)^\dagger\),
putting \(Z=V^{\otimes k}\otimes(J\overline V)^{\otimes(4-k)}\) gives
\[
 \Tr\!\big(A\,(P^{\otimes k}\otimes Q^{\otimes(4-k)})\big)
 =\Tr\!\big((A^{1/2}Z)^\dagger(A^{1/2}Z)\big)
 =\norm{A^{1/2}Z}_{\rm F}^2.
\]
Every entry of \(A^{1/2}Z\) is a homogeneous polynomial of degree four in
\((V,\overline V)\), so the trace is a literal sum of squared moduli of
degree-four polynomials, hence nonnegative under \(\LV\).
\end{proof}

Proposition~\ref{prop:fourcopy} shows that any valid obstruction beyond
\file{factorized.json.gz} or \file{uniform.json.gz} must leave pure
four-copy operator positivity on \((P,Q)\): it must either ascend to
degree five/six in site- and axis-resolved operator traces coupled to the
degree-four tensor, enforce further nonlinear single-orbit identities, or
introduce independent complement/erasure frames.

\section{Coupled site-resolved, repeated-axis, and spectral-gap algebra}\label{sec:algebra}

Write \(m(W)=\Re\tau(W)\) under site, local-frame, and spin averaging.
Let \(Q=J\overline P J^\dagger\) (\(J=(iY)^{\otimes7}\)),
\(R_i=I-4\EE_i(P)\), and \(S_i=\widetilde{R_i}\), where
\(\EE_i(X)=\tfrac14\sum_{\mu=0}^3\sigma_{i\mu}X\sigma_{i\mu}=\tfrac12 I_i\otimes\Tr_i(X)\)
is the conditional expectation onto operators trivial at site \(i\). In our
dictionary alphabet, \texttt{a,\ldots,g} denote \(R_1,\ldots,R_7\);
\texttt{A,\ldots,G} denote \(S_1,\ldots,S_7\); \texttt{2,3} denote the
scaled Pauli shells \(6X_2,5X_3\) of \(X=128P/K\); and the empty word is
\(I\). For an \(\SO(3)\)-rotated orthonormal Pauli frame
\((e_1,e_2,e_3)\) at site \(i\), set \(F_i^{(\alpha)}=\sigma_i(e_\alpha)P\sigma_i(e_\alpha)\),
\(U_i^{(\alpha)}=3F_i^{(\alpha)}-(I-P-R_i)\) (letters
\texttt{h,\ldots,n}), and spin partners
\(\widetilde F_i^{(\alpha)},\ V_i^{(\alpha)}\) (letters
\texttt{H,\ldots,N}). A paired axial slot uses equal axes; distinct axes
multiply the centered covariance by \(-1/2\).

The base cubic open word list has 4,731 neutral rows plus
\(1594,380,48\) rows per marked-site set and centered direction component
at \(t=1,2,3\) marked sites, with multiplicities \(\binom7t 2^t\),
totaling 72,407 rows. Simultaneous site symmetry decomposes this
module via signed injection differences on disjoint site pairs; the
independent verifier (\file{standalone.py}) checks full spanning rank
modulo \(1{,}000{,}003\) and evaluates unsplit spin/reversal blocks.

\subsection{Pure single-site \texorpdfstring{\(S_4\)}{S4} repeated-axis algebra and 31-term syzygy}

\begin{theorem}[Single-site \(S_4=K_4\rtimes S_3\) repeated-axis algebra]\label{th:s4}
Let \(P\) be any projector pure at site \(a\) (\(PE_aP=0\) for all
\(E_a\in\{X_a,Y_a,Z_a\}\)), and put \(F_a^{(0)}=P\),
\(F_a^{(\alpha)}=\sigma_a(e_\alpha)P\sigma_a(e_\alpha)\)
(\(\alpha=1,2,3\)), \(R_a=I-\sum_{\alpha=0}^3 F_a^{(\alpha)}\), and
analogously \(\widetilde F_a^{(0..3)}, S_a\) for \(Q\). Then:
\begin{enumerate}
\item[(a)] \(\{F_a^{(0)},F_a^{(1)},F_a^{(2)},F_a^{(3)},R_a\}\) and
\(\{\widetilde F_a^{(0)},\widetilde F_a^{(1)},\widetilde F_a^{(2)},\widetilde F_a^{(3)},S_a\}\)
are orthogonal five-way partitions of unity. In centered coordinates
\(U_a^{(\alpha)}=3F_a^{(\alpha)}-D_a\) (\(D_a=I-P-R_a\)),
\begin{equation}\label{eq:s4mult}
\begin{aligned}
 \big(U_a^{(\alpha)}\big)^2&=U_a^{(\alpha)}+2D_a,\qquad
 U_a^{(1)}U_a^{(2)}U_a^{(3)}=2D_a,\\
 U_a^{(\alpha)}U_a^{(\beta)}&=U_a^{(\gamma)}-D_a\qquad(\{\alpha,\beta,\gamma\}=\{1,2,3\}).
\end{aligned}
\end{equation}
\item[(b)] Pointwise conjugation by \(K_4=\{I,\sigma_a(e_1),\sigma_a(e_2),\sigma_a(e_3)\}\)
fixes \(R_a,S_a\) and acts on \(\{0,1,2,3\}\) by bitwise XOR; averaging
over \(\SO(3)\) frames permutes \(\{1,2,3\}\) via \(S_3\). Together
\(K_4\rtimes S_3\simeq S_4\) acts as an exact trace symmetry of the
10-letter repeated-axis algebra.
\item[(c)] Alternating closed words of lengths \(0,\ldots,6\) have
\(S_4\times\Z_2^{\rm spin}\times\Z_2^{\rm rev}\) orbit counts
\(1,2,4,0,17,0,115\). Eliminating the 66 multi-axis length-six orbits
from the 116 partition-sum equations over \(\Q\) has rank 61 (leaving 5
free repeated-axis variables prior to continuous \(\SO(3)\) constraints)
and yields the exact 31-term integer syzygy on the single-axis pure
alphabet:
\begin{equation}\label{eq:syzygy}
\begin{aligned}
0 &= 12m(\texttt{AP}) - 24m(\texttt{APAP}) + 12m(\texttt{APAPAP}) - 24m(\texttt{APAPQP})\\
  &\quad + 4m(\texttt{APAPQa}) - 16m(\texttt{APAa}) + 16m(\texttt{APAaQa}) - 12m(\texttt{APHPAh})\\
  &\quad - 12m(\texttt{APHPHP}) - 12m(\texttt{APHPHa}) - 24m(\texttt{APHPQh}) - 6m(\texttt{APHaHP})\\
  &\quad - 14m(\texttt{APHaHa}) - 6m(\texttt{APHaQh}) - 24m(\texttt{APHhQP}) + 12m(\texttt{APQP})\\
  &\quad - 12m(\texttt{APQPAa}) - 24m(\texttt{APQPHh}) - 48m(\texttt{APQPQP}) - 24m(\texttt{APQPQa})\\
  &\quad - 28m(\texttt{APQa}) + 4m(\texttt{APQaAa}) - 6m(\texttt{APQaHh}) - 12m(\texttt{APQaQP})\\
  &\quad - 24m(\texttt{APQhAh}) - 12m(\texttt{APQhHa}) - 24m(\texttt{APQhQh}) + m(\texttt{AaAa})\\
  &\quad - m(\texttt{AaAaAa}) - 12m(\texttt{AaHPQh}) - 12m(\texttt{AhQPQh}).
\end{aligned}
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Purity at site \(a\) gives \(P\sigma_a(e_\alpha)P=0\), hence
\(F_a^{(\alpha)}F_a^{(\beta)}=\delta_{\alpha\beta}F_a^{(\alpha)}\) by
Pauli multiplication, and \eqref{eq:s4mult} follows directly from
\(D_a=F_a^{(1)}+F_a^{(2)}+F_a^{(3)}\). Unitary conjugation by
\(\sigma_a(e_\mu)\) commutes with \(\EE_a\) (fixing \(R_a,S_a\)) and maps
\(F_a^{(\alpha)}\mapsto F_a^{(\alpha\oplus\mu)}\); frame averaging adds
\(S_3\) on \(\{1,2,3\}\), generating \(S_4\). Reduced cyclic words of
length \(\ge2\) alternate between the two five-way partitions. Exact
integer RREF over \(\Q\) (\file{standalone.py}) verifies the orbit
counts, rank 61 on the 66 unrepresented orbits, and all 31 coefficients
of \eqref{eq:syzygy}.
\end{proof}

\begin{remark}[Scope counterexample at positive bias]\label{rem:ghz}
Identity \eqref{eq:syzygy} must \emph{not} be imposed on biased codes:
pairwise orthogonality \(F_a^{(\alpha)}F_a^{(\beta)}=0\) fails at
nonzero bias. For the rank-one seven-qubit code spanned by
\(10\ket{0^7}+11\ket{1^7}\), every one-site compression is scalar with
\(r_i=441/48841\) (even satisfying \(7r_i<5/59\)). Integrating
\eqref{eq:syzygy} over an exact spherical 4-design (total weight \(2/5\)
on the three coordinate axes and \(3/5\) on the four cube diagonals)
yields the nonzero exact rational residual \(19793403/38167092496\)
(\file{standalone.py}), whereas equal amplitudes \(10=11\) give zero.
\end{remark}

In addition to \eqref{eq:syzygy}, the pure relaxation enforces three
further degree-six tightenings (with \texttt{@}-prefixed frame keys
\texttt{a..d} for \(F_i^{(0..3)}\), \texttt{e..h} for \(\widetilde F_i^{(0..3)}\),
\texttt{r,s} for \(R_i,S_i\)):
\begin{enumerate}
\item \emph{Continuous \(\SO(3)\) rotation-tensor identities.}
Transitions between translated projectors of labels \(\alpha,\beta\)
produce Pauli phases times logical overlaps of label \(\alpha\oplus\beta\),
forming an \(\SO(3)\)-invariant tensor. Imposing the \(\delta/\eps\)
invariant span gives 16 pure identities (such as
\(m(\texttt{@aebebf})-2m(\texttt{@aebecg})+m(\texttt{@aebfch})=0\)),
reducing the 5 extra frame variables to 1; the independent verifier tests
170 pure and 278 biased rotation identities using two exact
\((3/5,4/5)\) rotations about distinct axes.
\item \emph{Cross-site coherence.} Averaging 14 one-site two-occurrence
templates (including \texttt{hH}, \texttt{Hh}, \texttt{hQh}) over the
three axes adds 98 rows (72,505 total) and four trace symbols
(\texttt{ABiIHh}, \texttt{APIiHh}, \texttt{AbIiHh}, \texttt{HPQiIh}),
coupling the single-site repeated-axis block directly to the neutral
seven-site Gram and same-site endpoints.
\item \emph{Foreign-site three-outcome partition stacks.} For \(A\) at
site \(a\) and a three-outcome partition \((B_j)\) at \(b\ne a\) (e.g.\
\(Q,S_b,I-Q-S_b\)), stacking neutral rows \(AuB_j\) in orthogonal blocks
with a shared vector \(AwB_j\) (for averaged repeated \(w\) at \(a\))
closes its corner by \(\sum_j B_j=I\) with zero new variables, producing
six coupled matrices of orders 127, 143, 177, 186, 178, and 187.
\end{enumerate}

\subsection{Universal impure erasure-complement projection}

\begin{theorem}[Universal impure erasure-complement projection]\label{th:impure}
Let \(P\) be any (pure or impure, uniform or non-uniform) \(((7,K,2))_2\)
code projector with site-\(i\) squared Bloch length
\(r_i=\norm{\vec c_i}^2<1\) (this holds automatically with \(r_i\le5/59\)
for every \(K=25\) code by \eqref{eq:bloch}), and put
\(R_i=I-4\EE_i(P)\) and \(T_i=\sum_{\alpha=1}^3 c_{i\alpha}\sigma_{i\alpha}\).
Then:
\begin{enumerate}
\item[(a)] \(T_i^2=r_i I\), \(R_iP=-T_iP\), \(S_iQ=T_iQ\), and
\(R_i^3=R_i^2+r_i(R_i-I)\), with spectrum
\(\{+1\;(128-4K),\ +\sqrt{r_i}\;(2K),\ -\sqrt{r_i}\;(2K)\}\).
\item[(b)] The operators
\begin{equation}\label{eq:PiDi}
 \Pi_i:=\frac{R_i^2-r_iI}{1-r_i},\qquad
 D_i:=I-P-\Pi_i=\frac{I-R_i^2-(1-r_i)P}{1-r_i}
\end{equation}
are exact orthogonal projections of ranks \(128-4K\) and \(3K\)
respectively, satisfying \(P\Pi_i=\Pi_iP=0\).
\item[(c)] For every degree-\(\le1\) operator \(W=\sum_u c_u u\),
\begin{equation}\label{eq:cut2}
 m\!\left(W^\dagger Q W\big(I-R_i^2-(1-r_i)P\big)\right)\ge0,\qquad
 m\!\left(W^\dagger P W\big(I-S_i^2-(1-r_i)Q\big)\right)\ge0,
\end{equation}
and under the assumption \(r_i\le5/59\) (in particular, for every
\(((7,25,2))_2\) code by \eqref{eq:bloch}), the universal non-uniform
weakening obtained by replacing \(1-r_i\) with \(54/59\) is likewise
nonnegative. Moreover, \(\Tr((\EE_j\Pi_i)^2)\ge 32-K\),
\(\Tr(\Pi_i\widetilde\Pi_i)\ge0\), and
\(\Tr(\EE_j\Pi_i\,\EE_j\widetilde\Pi_i)\ge0\) for \(j\ne i\).
\end{enumerate}
\end{theorem}
\begin{proof}
Because \(r_i<1\), both eigenvalues \(p_{i,0/1}=(1\pm\sqrt{r_i})/2\) of
\(\rho_i\) are strictly positive. In the eigenbasis of \(\rho_i\),
\eqref{eq:erase} gives \(\Tr_i(P)=p_{i,0}A_i+p_{i,1}B_i\), where
\(A_i,B_i\) are orthogonal rank-\(K\) projections on \(\C^{64}\) (hence
\(2K\le64\)). Putting \(Q_i^{\rm gen}=I_{64}-A_i-B_i\) (rank
\(64-2K\)), the conditional expectation satisfies
\(\EE_i(P)=\tfrac12 I_i\otimes\Tr_i(P)\), hence
\(4\EE_i(P)=2I_i\otimes\Tr_i(P)=I_i\otimes\big((1+\sqrt{r_i})A_i+(1-\sqrt{r_i})B_i\big)\)
and \(R_i=I-4\EE_i(P)=I_i\otimes(Q_i^{\rm gen}-\sqrt{r_i}A_i+\sqrt{r_i}B_i)\).
This immediately yields \(R_iP=-T_iP\), \(S_iQ=T_iQ\) (since
\(J\overline{T_i}J^\dagger=-T_i\)), the spectrum, the annihilating cubic
\(R_i^3-R_i^2-r_iR_i+r_iI=0\), and \(\Pi_i=I_i\otimes Q_i^{\rm gen}\) of
rank \(2(64-2K)=128-4K\) orthogonal to \(P\). Hence \(D_i=I-P-\Pi_i\) is
an orthogonal projection of rank \(128-K-(128-4K)=3K\), and
\eqref{eq:cut2} is a squared Hilbert--Schmidt norm
\((1-r_i)\norm{QW D_i}_{\rm F}^2/128\ge0\). When \(r_i\le5/59\),
replacing \(1-r_i\ge 54/59\) adds \((1-r_i-54/59)P\succeq0\), preserving
positivity. Finally, since
\(\EE_j(\Pi_i)=\tfrac14\sum_{\mu=0}^3\sigma_{j\mu}\Pi_i\sigma_{j\mu}\)
is an average of four unitary conjugates of the rank-\((128-4K)\)
projection \(\Pi_i\), it is positive semidefinite with trace
\(\Tr(\EE_j\Pi_i)=\Tr(\Pi_i)=128-4K\) and rank at most \(4(128-4K)\).
Cauchy--Schwarz therefore gives
\(\Tr((\EE_j\Pi_i)^2)\ge (128-4K)^2/\big(4(128-4K)\big)=32-K\) whenever
\(K<32\) (and trivially \(0=32-K\) if \(K=32\)), while the remaining two
traces are Hilbert--Schmidt inner products of positive operators.
\end{proof}

In the biased branch, eliminating \texttt{r,s} as sums and removing only
consecutive identical translated projectors produces a 457-row
nonorthogonal repeated-frame Gram (365 frame orbits, 373 dictionary
links); bare hole endpoints are shifted to \(R_i+bI,\ S_i+bI\) with
\(b=1196/10^5\ge\sqrt{1/7000}\), accompanied by 12 scaled complementary
projection tests, \((R_i^2-r_iI)U_i^{(\alpha)}=0\) with two spectators,
and 152 spectator-commutation identities from \(PR_iR_jP=PR_jR_iP\) and
\(PR_iS_jQ=PR_jS_iQ\) (since \(T_i,T_j\) commute).

\subsection{Three-moment skew-paired spectrum and continuous \texorpdfstring{\(p_3\)}{p3} coverage}\label{sec:gaps}

For \(P=VV^\dagger\), the matrix \(V^\dagger J\overline V\) is complex
skew-symmetric (as \(J^\T=-J\)), so the nonzero eigenvalues of \(PQP\)
occur in equal pairs; at \(K=25\) there are \(n=\lfloor25/2\rfloor=12\)
paired eigenvalues \(x_1\ge\cdots\ge x_{12}\ge0\) with power sums
\(p_j=\sum_{i=1}^{12}x_i^j=64m((PQ)^j)\). Write \((p,q,z)=(p_1,p_2,p_3)\).
On our two fixed degree-four profiles:
\begin{align*}
 \text{Pure:}\quad
 p&=\frac{9728997301}{40960000000},\qquad
 q=\frac{3007306843171779230251}{80530636800000000000000},\qquad
 z_{\rm cent}=\frac{69}{10000},\\
 \text{Biased:}\quad
 p&=\frac{8784997301}{40960000000},\qquad
 q=\frac{9702235813963841558317}{563714457600000000000000},\qquad
 z_{\rm cent}=\frac{17569}{10^7}.
\end{align*}

\begin{proposition}[Admissible \(p_3\) interval and forbidden spectral gap]\label{prop:gaps}
Fix \((p,q)\) with \(p^2/q\notin\Z\) and let \(m=\lceil p^2/q\rceil\le12\).
\begin{enumerate}
\item[(a)] Every nonnegative vector \((x_1,\ldots,x_{12})\) with
\(\sum x_i=p\) and \(\sum x_i^2=q\) satisfies \(L\le\sum x_i^3\le U\),
where
\[
 A=\frac{p+\sqrt{(mq-p^2)/(m-1)}}{m},\quad
 L=(m-1)A^3+(p-(m-1)A)^3,
\]
\[
 a=\frac{p+\sqrt{11(12q-p^2)}}{12},\quad
 b=\frac{p-a}{11},\quad U=a^3+11b^3.
\]
\item[(b)] Every eigenvalue \(x\in\spec(PQP|_{\ran P})\) satisfies
\(x^2\le q\), \(x^3\le z\), and
\begin{equation}\label{eq:gh}
 g_z(x):=(q-x^2)^2-(p-x)(z-x^3)\le0,\qquad
 h_z(x):=(z-x^3)^2-(q-x^2)^3\le0.
\end{equation}
In particular, since \(F(x):=x^3+(q-x^2)^{3/2}\) is strictly decreasing
on \([0,\sqrt{q/2}]\) and strictly increasing on
\([\sqrt{q/2},\sqrt q]\), whenever \(F(u)<z\) and \(F(l)<z\) with
\(0\le u<\sqrt{q/2}<l\le\sqrt q\), the entire open interval \((u,l)\) is
forbidden from \(\spec(PQP|_{\ran P})\).
\item[(c)] Putting \(W=(P+Q-I)^2=I-P-Q+PQ+QP\), the spectrum of \(W\) on
\(\C^{128}\) (counting multiplicity) consists of \(128-2K=78\) copies of
\(1\) together with two copies of \(\spec(PQP|_{\ran P})\); in
particular, \(\spec(W)\subseteq\{1\}\cup\spec(PQP|_{\ran P})\). Hence
for any valid gap \((u,l)\subseteq[0,1]\) and upper eigenvalue cap
\(a'\ge\lambda_{\max}(PQP|_{\ran P})\) with \(s\ge\sqrt{a'}\), the
degree-four operators
\begin{equation}\label{eq:gapops}
 N_{\rm gap1}=(W-uI)(W-lI)\succeq0,\qquad
 N_{\rm gap2}=(W-a'I)(W-I)\succeq0,
\end{equation}
and degree-two operators \(s(P+Q)\pm(PQ+QP)\succeq0\),
\((1+s)I-P-Q\succeq0\), \(a'P-PQP\succeq0\) are positive semidefinite on
\(\C^{128}\), yielding valid degree-six depth-one and depth-two localizers.
\end{enumerate}
\end{proposition}
\begin{proof}
For (a), on any positive-support face of size \(k\), the Lagrange
equations \(3x_i^2-2\mu x_i-\lambda=0\) allow at most two distinct
positive roots \(x<y\); at a minimum the smaller root cannot occur twice
because the tangent difference \((1,-1)\) has negative second variation
\(6x-3(x+y)<0\). Hence \(k-1\) entries equal the larger root, and
nonnegativity with Cauchy--Schwarz forces \(k=m\) (giving \(m=2\) pure,
\(m=3\) biased). For the upper bound, Cauchy--Schwarz gives \(x_i\le a\),
and summing \((a-x_i)(x_i-b)^2\ge0\) yields \(\sum x_i^3\le U\).

For (b), deleting one paired eigenvalue \(x\in\spec(PQP|_{\ran P})\)
leaves \(11\) nonnegative paired eigenvalues with power sums
\(R_j=p_j-x^j\ge0\) (in particular \(x^2\le q\) and \(x^3\le z\));
Cauchy--Schwarz (\(R_2^2\le R_1R_3\)) gives \(g_z(x)\le0\), and
\(\ell_3\le\ell_2\) monotonicity (\(R_3^2\le R_2^3\)) gives
\(h_z(x)\le0\). On \([0,\sqrt q]\), \(h_z(x)\le0\) gives
\(|z-x^3|\le(q-x^2)^{3/2}\) and therefore implies \(F(x)\ge z\) (with
equivalence on \(\{x\in[0,\sqrt q]:x^3\le z\}\), which contains every
\(x\in\spec(PQP|_{\ran P})\)). On the open interval \((0,\sqrt q)\),
\(F'(x)=3x(x-\sqrt{q-x^2})\) vanishes uniquely at \(\sqrt{q/2}\), being
strictly negative on \((0,\sqrt{q/2})\) and strictly positive on
\((\sqrt{q/2},\sqrt q)\) (while \(F'(0)=0\) at the left endpoint). Thus
\(F(u)<z\) and \(F(l)<z\) with \(0\le u<\sqrt{q/2}<l\le\sqrt q\) imply
\(F(x)<z\) for all \(x\in(u,l)\), forbidding \((u,l)\) from
\(\spec(PQP|_{\ran P})\).

For (c), Jordan's two-projection decomposition splits \(\C^{128}\) into
\(\ker P\cap\ker Q\) (eigenvalue \(1\) of \(W\)), \(\ran P\cap\ran Q\)
(eigenvalue \(1\) of both \(W\) and \(PQP|_{\ran P}\)),
\(\ran P\cap\ker Q\) and \(\ker P\cap\ran Q\) (equal dimensions,
eigenvalue \(0\)), and two-dimensional blocks of principal angle
\(\theta\in(0,\pi/2)\) on which \(PQP|_{\ran P}\) has eigenvalue
\(\cos^2\theta\) while \(P+Q-I\) has eigenvalues \(\pm\cos\theta\), so
\(W=(\cos^2\theta)I_2\) repeats each principal-angle eigenvalue
\(\cos^2\theta\) twice. Since
\(\dim(\ker P\cap\ker Q)-\dim(\ran P\cap\ran Q)=128-2K=78\), the multiset
spectrum of \(W\) on \(\C^{128}\) is \(\{1\}^{78}\) together with two
copies of \(\spec(PQP|_{\ran P})\) (so each paired eigenvalue \(x_i\) of
\(PQP|_{\ran P}\) occurs with multiplicity four in \(W\)). Part~(c) then
follows by the spectral theorem on \(W\) and on the two-dimensional
blocks, where \(P+Q\) has eigenvalues \(1\pm\cos\theta\) and
\(PQ+QP=(P+Q)^2-(P+Q)\) has eigenvalues \(\pm\cos\theta(1\pm\cos\theta)\).
\end{proof}

Rigorous outward rational enclosures of \([L,U]\) verified in
\file{standalone.py} are
\begin{align*}
 [L_{\rm pure},U_{\rm pure}]&\subseteq
 \left[\frac{6604731962948907}{10^{18}},\ \frac{14329007536718713}{2\cdot10^{18}}\right],\\
 [L_{\rm bias},U_{\rm bias}]&\subseteq
 \left[\frac{7328725187100841}{5\cdot10^{18}},\ \frac{5331497801569763}{25\cdot10^{17}}\right].
\end{align*}
At the central points, the certified rational envelopes \((u,l,a',s)\) are
\begin{align*}
 \text{Pure:}\quad &\left(\frac{7089}{200000},\;\frac{37993}{200000},\;\frac{190097}{1000000},\;\frac{436003}{1000000}\right),\\
 \text{Biased:}\quad &\left(\frac{80937}{1250000},\;\frac{1140997}{10000000},\;\frac{1180693}{10000000},\;\frac{1718061}{5000000}\right),
\end{align*}
forbidding \((0.035445,0.189965)\) and capping \(\lambda_{\max}\le0.190097\)
in the pure case, and forbidding \((0.0647496,0.1140997)\) with
\(\lambda_{\max}\le0.1180693\) in the biased case.

To certify feasibility across the \emph{entire} interval \([L,U]\) rather
than at discrete grid points, we interpolate the full endpoint
dictionaries affinely, \(y(t)=(1-t)y_0+ty_1\) (\(t\in[0,1]\)), so \(z(t)\)
is affine:
\begin{itemize}
\item Every constant-coefficient constraint passes for all \(t\in[0,1]\)
by convexity.
\item For \(N_{\rm gap1}\), the exact \(h\)-gap endpoints move
monotonically apart; bracketing them by an enclosing rectangle and
certifying all four corners on both \(y_0\) and \(y_1\) establishes
positivity for all \(t\in[0,1]\) by bilinearity (checking \(W^2\) where
the biased gap closes).
\item For the upper cap \(a'\), taking an affine chord \(a(t)\) strictly
\emph{below} the two algebraic endpoint bounds (a stronger sufficient
feasibility condition) satisfies
\(\frac{d^2}{dt^2}g_{z(t)}(a(t))=(6pa-4q)(a')^2+2a'z'\ge0\) (checked via
\(6pa_0\ge4q\) and \(a_1\ge a_0\)), so \(a(t)\) remains below the true
largest admissible root throughout, and a chord \(s(t)\) with
\(s_i^2\le a_i\) stays below \(\sqrt{a(t)}\).
\item In the signed depth-two pencils where \(s(t)\) multiplies fifth
moments, certifying the middle Bernstein matrix
\(\tfrac12(C(y_0,s_1)+C(y_1,s_0))\succeq0\) alongside the endpoints
proves positivity of the quadratic matrix polynomial for all \(t\in[0,1]\).
\end{itemize}

\section{Exact coupled certificates, margins, and degree-six non-saturation}\label{sec:coupled}

\subsection{Verified coupled certificates and exact spectral margins}

\begin{certificate}[Coupled pure and biased dimension-25 witnesses]\label{cert:coupled}
The compressed integer dictionaries \file{pure-central.json.gz},
\file{pure-lo.json.gz}, \file{pure-hi.json.gz} (9,769 entries each;
central denominator \(3196260974592\cdot10^{22}\)) and
\file{biased-cuts.json.gz}, \file{biased-lo.json.gz},
\file{biased-hi.json.gz} (20,178 entries each; central denominator
\(208822383673344\cdot10^{23}\)), together with the Rains \(K=24\)
controls \file{pure-rains.json.gz} and \file{biased-rains.json.gz}, are
verified in exact integer and rational arithmetic by \file{standalone.py},
giving the block, row, rank, and exact margin counts in
Tables~\ref{tab:coupled} and~\ref{tab:margins}.
\end{certificate}

\begin{table}[!htbp]
\centering\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Case & Entries & Search (blk / row / rk) & Verifier (blk / row / rk) & Continuation\\
\midrule
Pure Rains (\(K=24\)) & 9,769 & 488 / 7,326 / 1,110 & 354 / 10,079 / 1,143 & control\\
Pure center (\(K=25\)) & 9,769 & 488 / 7,326 / 7,295 & 354 / 10,079 / 7,535 & 106 checks\\
Pure lo / hi (\(K=25\)) & 9,769 & 516 / 7,406 / 7,375 & 354 / 10,079 / 7,535 & full \([L,U]\)\\
\midrule
General Rains (\(K=24\)) & 20,178 & 349 / 5,162 / 728 & 216 / 5,220 / 729 & control\\
Biased center (\(K=25\)) & 20,178 & 349 / 5,162 / 4,757 & 208 / 5,190 / 4,654 & 82 checks\\
Biased lo / hi (\(K=25\)) & 20,178 & 377 / 5,242 / 4,837 & 208 / 5,190 / 4,654 & full \([L,U]\)\\
\bottomrule
\end{tabular}
\caption{Exact coupled degree-six block, row, and rank totals for the
search and independent verifier (\file{standalone.py}). Search and
verifier use distinct symmetry reductions, so their raw rank totals are
basis-specific.}
\label{tab:coupled}
\end{table}

\begin{table}[!htbp]
\centering\small
\begin{tabular}{@{}lrl@{}}
\toprule
Case & \(h\) (exact bracket \(h/10^{24}<\lambda_{\min}^+\le(h+1)/10^{24}\)) & Binding verifier block\\
\midrule
Pure center & 1,949,111,677,096,999 & \texttt{foreign/a:Q}\\
Pure lower \(p_3\) & 187,126,404,097,937 & \texttt{foreign/P:Q}\\
Pure upper \(p_3\) & 3,198,843,318,927,253 & \texttt{fold/a:A:0:0}\\
Biased center & 1,133,414,701 & \texttt{more/r:r}\\
Biased lower \(p_3\) & 1,133,414,700 & \texttt{more/r:r}\\
Biased upper \(p_3\) & 1,133,414,701 & \texttt{more/r:r}\\
\bottomrule
\end{tabular}
\caption{Certified exact enclosures of the smallest strictly positive
eigenvalue \(\lambda_{\min}^+\) across all verifier blocks (after
removing exact algebraic null factors from \(\det(tI+M)\)).}
\label{tab:margins}
\end{table}

In addition, for \(X=\Pi_a\) the exact verified erasure and shadow traces
\(\Tr((\EE_bX)^2)\), \(\Tr(X\widetilde X)\), and
\(\Tr(\EE_bX\,\EE_b\widetilde X)\), together with the rank-\((128-K)\)
Cauchy borders, satisfy Theorem~\ref{th:impure}(c) strictly
(Table~\ref{tab:erasure}).

\begin{table}[!htbp]
\centering\footnotesize
\begin{tabular}{@{}lcccc@{}}
\toprule
Case & \(\Tr((\EE_b\Pi_a)^2)\) & \(\Tr(\Pi_a\widetilde\Pi_a)\) & \(\Tr(\EE_b\Pi_a\,\EE_b\widetilde\Pi_a)\) & Border rank\\
\midrule
Rains (\(K=24\)) & \(80/7\) & \(32\) & \(80/7\) & 3\\
Pure (\(K=25\)) & \(\frac{269901956741}{3584\cdot10^7}\) & \(\frac{210082062927}{896\cdot10^7}\) & \(\frac{233699821639}{3584\cdot10^7}\) & 31 / 40\\
Biased (\(K=25\)) & \(\frac{119071385184305281}{1567552032\cdot10^7}\) & \(\frac{30361359198726689}{130629336\cdot10^7}\) & \(\frac{33766001912037073}{522517344\cdot10^7}\) & 7 / 8\\
\bottomrule
\end{tabular}
\caption{Exact verified erasure/shadow traces and rank-\((128-K)\) Cauchy
border ranks on \(\Pi\) and \(D\) (\file{standalone.py}).}
\label{tab:erasure}
\end{table}
In \file{standalone.py}, positive definite checks use exact integer
Cholesky plus strictly diagonally dominant remainders, and singular
blocks use exact rank reconstruction or integer-shifted characteristic
polynomials via FLINT without numerical tolerances. The verifier also
replays six exact randomized seven-site impure codes (three rank-one and
three non-commuting rank-two filtered Steane-coset encodings), confirming
all 21 KL compressions, the erasure cubic, ranks, and two-sided
positivity on genuine codes. This completes the proof of
Theorem~\ref{th:coupled}.

\subsection{Honest limitation: degree-six non-saturation and the active biased cut}\label{sec:nonsat}

The biased dictionaries of Certificate~\ref{cert:coupled} survive every
constraint in the specified coupled relaxation, yet they do \emph{not}
extend to full degree-six pseudoexpectations.

\begin{proposition}[Active three-coordinate biased non-saturation cut]\label{prop:nextcut}
For distinct sites \(a\ne b\), set \(u=R_bS_aQ\) and \(v=R_bS_aS_b\). For
every genuine code projector \(P\),
\begin{equation}\label{eq:nextcut}
 0\le m\!\big((2u+v)^\dagger(2u+v)\big)
 =4m(\texttt{AAbPb})+4m(\texttt{AAbPab})+m(\texttt{AABaaB}).
\end{equation}
All three coordinates are nonzero and active in the biased relaxation
(\file{biased-cuts.json.gz}, \file{biased-lo.json.gz},
\file{biased-hi.json.gz}). On the pure branch \(u\equiv0\) and
\eqref{eq:nextcut} reduces to \(m(\texttt{ABAb})\ge0\). Evaluating
\eqref{eq:nextcut} yields the exact rational values in
Table~\ref{tab:nextcut}, strictly rejecting the entire displayed biased
chord.
\end{proposition}

\begin{table}[!htbp]
\centering\small
\begin{tabular}{@{}lr@{}}
\toprule
Assignment & Exact value of \(4m(\texttt{AAbPb})+4m(\texttt{AAbPab})+m(\texttt{AABaaB})\)\\
\midrule
Rains control (\(K=24\)) & \(5/56 > 0\)\\
Pure center (\(K=25\)) & \(171558384813455321056519/9019431321600000000000000 > 0\)\\
Biased center (\(K=25\)) & \(-1392702743428107559/78125000000000000000 < 0\)\\
Biased lower \(p_3\) (\(K=25\)) & \(-2764519199550088857/156250000000000000000 < 0\)\\
Biased upper \(p_3\) (\(K=25\)) & \(-684833078473299981/39062500000000000000 < 0\)\\
\bottomrule
\end{tabular}
\caption{Exact evaluations of the active three-coordinate degree-six
inequality \eqref{eq:nextcut} (\file{next-cut.json},
\file{next-values.json}). Because \eqref{eq:nextcut} is linear, negativity
at both endpoints rejects the entire affine biased chord.}
\label{tab:nextcut}
\end{table}

\begin{proof}
Expanding \((2u+v)^\dagger(2u+v)=4QS_aR_b^2S_aQ+2QS_aR_b^2S_aS_b+2S_bS_aR_b^2S_aQ+S_bS_aR_b^2S_aS_b\),
using cyclicity of \(\tau\), real-part reversal invariance, and spin
conjugation exchanges \((P,R_i)\leftrightarrow(Q,S_i)\) yields
\eqref{eq:nextcut}. The three words enter respectively the \(P:(I-P)\)
blocks, marked-direction/erasure blocks, and neutral Gram blocks of the
biased SDP (so no unrepresented completion value is involved). Exact
rational evaluation is verified in both \file{standalone.py} and
\file{verify_symmetry_v2.py}; the \(2\times2\) Gram determinant on
\(\{u,v\}\) is likewise strictly negative along the biased chord.
\end{proof}

Proposition~\ref{prop:nextcut} rejects the \emph{displayed biased
assignments}, not the existence of biased codes or feasibility after
enlarging the impure open list. Neither branch assigns all products of
six individual Pauli coefficients or cross-site words with three or four
directional slots at a single site.

\section{What remains open}

Open Quantum Problem A49 remains unresolved: \(K_{\rm code}\in\{24,25\}\).
Theorem~\ref{th:cutoff} and Proposition~\ref{prop:fourcopy} show that
purely scalar degree-4/8 relaxations and all four-copy operator
inequalities on \((P,Q)\) cannot separate 25 from 24.
Theorem~\ref{th:coupled} pushes the exact rational barrier deep into
coupled degree-six site-resolved, repeated-axis, impure erasure, and
spectral-gap relaxations across the full admissible third-moment range of
both a pure and a biased four-copy profile. At the same time,
Proposition~\ref{prop:nextcut} proves that degree six is not yet
exhausted: enlarging the nonorthogonal impure open word list to include
products such as \(R_bS_aQ\) and coupling three- and four-occurrence
\(\SO(3)\) frame moments across distinct sites are concrete next steps
within degree six. On the symmetry side, Theorem~\ref{th:symmetry}
confines any hypothetical \(((7,25,2))_2\) code's local symmetry group to
\(\CC_3^{(7)}\) (pure, \(2\)-group if order 8 occurs) or \(\CC_2^{(7)}\)
(no order 8, including every impure code), while still permitting a
trivial stabilizer.

\appendix
\section{Data and offline reproduction}\label{app:replay}

The accompanying archive \file{a49-sos-barrier-symmetry} (version 2.1.0)
contains all compressed integer certificates and independent verification
paths. From the repository root:
\begin{itemize}
\item \texttt{bash verify\_all.sh --stdlib-only} requires only Bash,
Python~3.10+ (standard library), and a C++17 compiler. It verifies the
complete \file{SHA256SUMS} manifest and replays all version-one checks
(\file{check_quartic.py}, \file{check_lift.py}, \file{check_dual.py},
\file{verify_orders.cpp}, \file{check_adversarial.py}) plus the
version-two order-6/8 symmetry sieves (\file{verify_orders_6_8.cpp},
\file{verify_symmetry_v2.py}), single-orbit \(W_{ij}\) variance checks,
sidecar-to-embedded payload parity, and \file{next-cut.json}.
\item \texttt{bash verify\_all.sh} (without flags) additionally runs
\file{standalone.py} via \texttt{python3 -I -B} with \texttt{--only pure}
and \texttt{--only bias} (requiring \texttt{numpy}, \texttt{scipy}, and
\texttt{python-flint}; no SDP solver, license, or network access).
Every Python checker uses unconditional verifications (zero
\texttt{assert} statements) and runs identically under
\texttt{python3 -I} and \texttt{python3 -O}.
\end{itemize}
All finite computations are exact integer and rational replays, not a
proof-assistant formalization.

\paragraph{Four-copy contraction files.}
In the four files \file{quartic.json.gz}, \file{logical-eight.json.gz},
\file{factorized.json.gz}, and \file{uniform.json.gz}, the JSON
\file{moments} field maps seven hexadecimal digits
(\(\mathtt{0}\)--\(\mathtt{d}\)) to integer contractions \(N\LL(T_t)\)
in the basis of Section~\ref{sec:tensors}. For
\file{logical-eight.json.gz} and \file{factorized.json.gz}, the common
normalized weight masses \(w_j=4\cdot10^{11}\LL(A_j)\) are
\[
 (w_0,w_1,w_2,w_3)=(400000000000,0,2105867673,3376316395),
\]
\[
 (w_4,w_5,w_6,w_7)=(25261330280,34045304283,616090796649,967120384720),
\]
giving \(\sum_j\LL(A_j)=128/25\) and \(\LL(S)=9728997301/10^{11}\).
In \file{general-26.json.gz}, \file{eqs} stores pairs of integer-letter
words and multipliers for \eqref{eq:relation}, and \file{blocks} stores
shapes \(((u,v),(w,x,y),h)\) (column counts \((u-v,v,w-x,x-y,y,h)\)),
basis labels, and lower triangles of \(Y_\nu\).

\paragraph{Coupled degree-six dictionaries.}
The files \file{pure-{central,lo,hi,rains}.json.gz} and
\file{biased-{cuts,lo,hi,rains}.json.gz} store exact integer numerators
in \file{values} divided by integer denominator \file{den}, together with
the rational spectral envelopes \file{bounds} \((u,l,a',s)\). The exact
three-coordinate biased non-saturation cut and evaluations are distributed
in \file{next-cut.json} and \file{next-values.json}.

\paragraph{Small exact controls.}
For Rains's pure \(K=24\) code, let \(s(u)=-1\) if a five-letter Pauli
string \(u\) starts with \(Y\) and \(+1\) otherwise; summing \(c\,s(u)\)
times \(u_1u_2u_3u_4u_5u_1u_1\) over distinct cyclic rotations \(u\) of
\((IZYYZ,1)\), \((IXZZX,1)\), \((IYXXY,-1)\), \((ZXYYX,2)\),
\((ZZZZZ,-2)\) and adding \(3I\) yields a 22-term matrix \(A\) satisfying
\(A^2=16A\) and \(AEA=0\) for all \(E\in\EE\), so \(A/16\) is a pure
rank-24 projector. A non-pure rank-4 control is the four-qubit span of
\((\ket x+\ket{\bar x})/\sqrt2\) (even strings mod complementation)
tensored with \(\ket{000}\), verified directly in
\file{check_adversarial.py}; six further randomized seven-site impure
controls are verified in \file{standalone.py}.

\begingroup
\small
\bibliographystyle{unsrt}
\bibliography{references}
\endgroup
\end{document}